\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{tikz-cd}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A proof of the Cao--Kool--Monavari crepant resolution conjecture for Calabi--Yau fourfolds},pdfauthor={Mengzhudong Feng},pdfsubject={AI-generated preprint on cyclic and Klein-four quotients of affine four-space}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\HH}{\operatorname{Hilb}}
\newcommand{\RH}{\mathbf R\!\operatorname{Hom}}
\newcommand{\RG}{\mathbf R\Gamma}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\PE}{\operatorname{PE}}
\newcommand{\PL}{\operatorname{PL}}
\newcommand{\orb}{\mathrm{orb}}
\newcommand{\pt}{\mathrm{PT}}
\newcommand{\vir}{\mathrm{vir}}
\newcommand{\coh}{\mathrm{coh}}

\newcommand{\oc}{\mathcal X}
\newcommand{\lam}{\lambda_{-1}}

\allowdisplaybreaks[2]
\title[The CKM crepant resolution correspondence]{A proof of the Cao--Kool--Monavari crepant resolution conjecture for Calabi--Yau fourfolds}
\author{Mengzhudong Feng}
\email{research@timfeng.com}
\date{}
\subjclass[2020]{14N35, 14D20, 14C05}
\keywords{Donaldson--Thomas theory, crepant resolution, stable pairs, equivariant K-theory}
\begin{document}
\begin{abstract}
Cao, Kool and Monavari conjectured that the Donaldson--Thomas series of
points on certain quotient fourfolds factors into a point series and two
stable-pair series on a crepant resolution. We prove their Conjecture~5.16
for the cyclic and Klein-four actions. The identity holds in equivariant
$K$-theory at generic weights and mass, in every degree and curve class.
On the orbifold, factorization over disjoint supports bounds the poles of
the plethystic logarithm. The cyclic formula then determines the
contribution along each of the three Klein-four branches. On the
resolution, two framings give a recurrence in the Euler characteristic
of a stable pair. Its boundary values follow from the derived McKay
correspondence. With these global orientations we obtain the
abelian stable-pair formula of CKM, both of their orbifold point
formulas and the cohomological products.
This is an AI-generated preprint. OpenAI's ChatGPT and Codex developed
the proposed arguments, drafted the manuscript and helped check the calculations.
\end{abstract}
\maketitle

\section*{Introduction}
A point of a quotient stack carries information about its stabilizer.
For a finite subscheme, this information enters the count through the
representation on its functions. How can the same count be recovered
on a resolution of the coarse space? The crepant resolution conjecture
of Cao, Kool and Monavari (CKM) answers this question using the curves
contracted to points. It expresses the orbifold point series as the
product of the point series on the resolution and two stable-pair
series on its contracted curves \cite[Conj.~5.16]{CKM}.

\subsection*{The two geometries}
Work over $\C$ and write $\A^d$ for affine $d$-space. CKM consider a
finite abelian group $G\subset\mathrm{SU}(4)$ all of whose elements
have age at most one. For eigenvalues $\exp(2\pi\sqrt{-1}\,a_j)$,
$0\le a_j<1$, the age is $\sum_j a_j$. By \cite[Prop.~2.1]{CKM},
such a group acts through $\mathrm{SU}(2)$ on two coordinates or through
$\mathrm{SO}(3)$ on three. A finite abelian subgroup of $\mathrm{SU}(2)$
is cyclic. Commuting rotations in $\mathrm{SO}(3)$ either have a common
axis or belong to the group of half-turns about three perpendicular
axes. A cyclic rotation has eigenvalues $1,\zeta,\zeta^{-1}$ on the
complexified three-space \cite[Rem.~4.11]{CKM}. Thus the nontrivial
actions in the conjecture are, up to conjugacy,
\[
\begin{array}{ll}
 G=\mu_r,\ r\ge2
    & (x_1,x_2,x_3,x_4)\text{ of weights }(1,-1,0,0)\pmod r,\\
 G=(\Z/2)^2
    & x_1,x_2,x_3\text{ of distinct nontrivial characters, }x_4\text{ invariant}.
\end{array}
\]
Here $\mu_r$ denotes the group of complex $r$th roots of unity.
Put $\oc=[\A^4/G]$ and let $S=\operatorname{Spec}\C[x_1,x_2,x_3,x_4]^G$
be its coarse space. A $G$-cluster is a $G$-invariant finite subscheme
whose coordinate ring is the regular representation. The Nakamura
resolution $X=G\text{-}\HH(\A^4)$ parametrizes such clusters. Its
universal cluster $\mathcal Z\subset X\times\A^4$ fits into the
following commutative diagram.
\begin{equation}\label{intro:spaces}
\begin{tikzcd}[row sep=1.3em,column sep=2.1em]
 & {[\mathcal Z/G]} \arrow[dl,swap,"\mathrm{pr}_X"]
                    \arrow[dr,"\mathrm{pr}_{\oc}"] & \\
 X \arrow[dr,swap,"f"] & & \oc \arrow[dl,"\pi"]\\
 & S &
\end{tikzcd}
\end{equation}
Here $f$ sends a cluster to the image of its support and $\pi$ is the
coarse quotient map. In a cluster algebra the invariant summand is
spanned by the unit. Thus $x_4$ acts by a scalar specifying a point
of $\A^1$, also in families, and $X=Y\times\A^1$ for
$Y=G\text{-}\HH(\A^3)$. The three-dimensional
action preserves the standard volume form. The McKay theorem gives the
crepant resolution in dimension three and the equivalence with kernel
the universal cluster \cite[Thm.~1.2]{BKR}. Taking its product with
the fourth line gives the correspondence in \eqref{intro:spaces}.
The two upper arrows define the Fourier--Mukai functor
\[
 \Phi=\mathbf R(\mathrm{pr}_{\oc})_*\,\mathbf L(\mathrm{pr}_X)^*
   \colon D^b\operatorname{Coh}(X)\xrightarrow{\ \sim\ }
   D^b\operatorname{Coh}(\oc)=D^b_G\operatorname{Coh}(\A^4).
\]
The category on the right consists of bounded complexes of
$G$-equivariant coherent sheaves, up to quasi-isomorphism.
Every proper curve in $X$ is contracted by $f$ since $S$ is affine.
Write $[C_1],\ldots,[C_h]$ for the McKay basis of exceptional
curve classes, indexed by the nontrivial characters of $G$, with
$h=|G|-1$ \cite[(2.1), \S4.2]{CKM}.

\subsection*{Three equivariant indices}
Let $T$ be the diagonal torus preserving the volume form, denoted
$T_2$ for the abelian actions in \cite[\S4.1]{CKM}. Its coordinate
function characters $t_1,t_2,t_3,t_4$ satisfy $\prod_jt_j=1$.
Write $w=t_4$. The mass $y$ is the character of a further torus
$\C_y^*$ acting trivially on the spaces. We take the cover $\mathbb T$
of $T\times\C_y^*$ obtained by adjoining half-characters and write
$\mathbb F=\operatorname{Frac} R_{\Q}(\mathbb T)$ for the fraction
field of its rational representation ring. For a character $z$ and
a virtual character $\sum_z m_z z$ set
\[
 [z]=z^{1/2}-z^{-1/2}, \qquad
 \left[\sum_z m_z z\right]=\prod_z[z]^{m_z}.
\]
We use brackets of bundles by the splitting principle whenever the
indicated denominators are invertible.

On a Calabi--Yau fourfold, the Serre pairing makes the trace-free
deformation complex of an ideal or a stable pair self-dual up to shift.
An orientation chooses a trivialization of its determinant line
compatible with the induced quadratic form. This fixes the sign of the
square-root Euler class in virtual localization \cite[\S4.3, Thm.~7.3]{OT}.
If $M$ is one of the moduli spaces below, write
$\widehat{\OO}^{\vir}_{M,o}$ for its twisted virtual structure sheaf
with orientation $o$. For its tautological complex $V_M$ put
\[
 \mathsf I(M,V_M)=\chi^{\mathrm{loc}}_{\mathbb T}
       \bigl(M,\widehat{\OO}^{\vir}_{M,o}\otimes[yV_M^\vee]\bigr)
       \ \in\mathbb F .
\]
Here $\chi^{\mathrm{loc}}$ denotes pushforward from the proper fixed
locus with the virtual normal factor of \cite[Thm.~7.3]{OT}. This is
the trivial-line insertion of \cite[Defs.~3.4, 5.3]{CKM}. We use
$G_0^{\mathbb T}(M)$ for the Grothendieck group of equivariant coherent
sheaves and $K^0_{\mathbb T}(M)$ for the group of equivariant perfect
complexes, which acts on it by tensor product.

Let $\mathbf q=(q_0,\ldots,q_h)$ record the character multiplicities,
with $0$ indexing the trivial character. The three moduli problems are
as follows.
\begin{itemize}
\item $M_v=\HH^v(\oc)$ parametrizes $G$-equivariant quotients
  $\C[x_1,x_2,x_3,x_4]\twoheadrightarrow B$ with character
  multiplicities $v=(v_0,\ldots,v_h)$. The tautological bundle
  $V_{\orb}$ has fibre $B^G$, of rank $v_0$.
\item $\HH^n(X)$ parametrizes length-$n$ subschemes $Z\subset X$.
  Its tautological bundle $V_X$ has fibre $H^0(Z,\OO_Z)$.
\item $P_n(X,\beta)$ parametrizes stable pairs
  $\OO_X\xrightarrow{s}F$ with $F$ a pure one-dimensional sheaf of
  proper support, $[F]=\beta$, $\chi(F)=n$, and $\operatorname{coker}s$
  zero-dimensional. The tautological complex $V_{\pt}$ is the derived
  pushforward of the universal sheaf, with fibre $\RG(X,F)$.
\end{itemize}
For $\HH^n(X)$ every fixed zero-cycle is supported on the finitely many
fixed points of $X$, and Hilbert--Chow is proper. For $M_v$ the fixed
locus is the finite set of coloured monomial ideals
\cite[Lem.~5.5 and \S5.6]{CKM}. Properness of the stable-pair fixed locus
for $\beta\ne0$ follows from \cite[Prop.~4.2]{CKM}, applied to the
volume torus of either abelian action.

Give the empty object weight one. With $\mathbf q^v=\prod_{i=0}^h q_i^{v_i}$
and $Q^\beta=\prod_{i=1}^h Q_i^{\beta_i}$ for
$\beta=\sum_i\beta_i[C_i]$, the definitions are
\begin{align*}
 Z_{\orb}(\mathbf q)
   &=1+\sum_{v\ne0}\mathsf I(M_v,V_{\orb})\,\mathbf q^v,\\
 Z_0(q)
   &=1+\sum_{n\ge1}\mathsf I(\HH^n(X),V_X)\,q^n,\\
 Z_{\pt}(q,Q)
   &=1+\sum_{\substack{\beta>0\\ n\in\Z}}
                \mathsf I(P_n(X,\beta),V_{\pt})\,q^n Q^\beta .
\end{align*}
Here $\beta>0$ means a nonzero effective class. The $t_j$ and $y$
are common to all three series and are suppressed in their arguments.

\subsection*{The conjecture and its proof}
One copy of the regular representation has multiplicity one in every
colour. Use its variable for the point degree on $X$ and measure the
remaining multiplicities relative to the trivial colour. Explicitly,
\begin{equation}\label{intro:variables}
 q=\prod_{j=0}^h q_j,\qquad Q_i=q_i\ (i>0),\qquad
 \mathbf q^v=q^nQ^\gamma,\quad n=v_0,\quad\gamma_i=v_i-n.
\end{equation}
A regular colour vector has $\gamma=0$. In order two, for example,
the vectors $(1,0)$ and $(1,2)$ contribute to $qQ_1^{-1}$ and $qQ_1$,
respectively.

\smallskip
\noindent\textbf{Crepant resolution correspondence
\cite[Conj.~5.16]{CKM}.} \emph{For each of the two actions there are
orientations for which, after \eqref{intro:variables},}
\begin{equation}\label{crc}
     Z_{\orb}(q,Q)=Z_0(q)\,Z_{\pt}(q,Q)\,Z_{\pt}(q,Q^{-1}).
\end{equation}
Here $Q^{-1}=(Q_1^{-1},\ldots,Q_h^{-1})$. The two sides lie in
$\mathcal R=\mathbb F[Q_1^{\pm1},\ldots,Q_h^{\pm1}][[q]]$.
Indeed each nontrivial colour of the polynomial ring is generated over
the invariant ring by $x_1^i,x_2^{r-i}$ in cyclic type or by
$x_i,x_jx_k$ in Klein type, with $i,j,k$ distinct. Thus $v_i\le2v_0$.
On the resolution Lemma~\ref{face} gives $0\le\beta_i\le n$. Every
coefficient of $q^n$ is a finite Laurent polynomial in the curve
variables, so inversion and multiplication are defined coefficientwise.

Theorems~\ref{cyclic} and~\ref{klein} establish \eqref{crc} at generic
weights and mass. For each group, CKM proved that their stable-pair
Conjecture~4.3 together with their orbifold Conjecture~5.13 (cyclic)
or~5.14 (Klein four) implies \eqref{crc} \cite[Thm.~5.17]{CKM}.
Here we first compute the normalized orbifold index, then determine
the pair index from its geometric boundary values and a recurrence.
Comparing these two series proves \eqref{crc}. Corollaries
\ref{cor:ckm-pt} and~\ref{cor:ckm-orb} express the results in CKM's
original variables.

We use the fourth coordinate to fix orientations
on whole moduli spaces. Projection from $Y\times\A^1$ presents a
compactly supported sheaf by a sheaf on $Y$ and an endomorphism. The
same description holds equivariantly on the affine cover of $\oc$.
Scale this endomorphism and the section by a common parameter. At
zero the quadratic complex splits into a half and its dual. Evaluating
their determinant lines gives an orientation. The endpoint is taken in
the stack of complexes, which permits the section to vanish. We transport
the orientation along the family and multiply it by $(-1)^n$ in degree
$n$. Lemmas~\ref{omass} and~\ref{lem:short-translation} give the
comparisons on the orbifold and the pair space. For points on $X$ use
the chart-compatible fourth-direction orientation of
\cite[Prop.~3.6]{Liu} with the same degree sign.

To describe the dependence on curve class in \eqref{crc}, let $\psi^k$
be the Adams operation on $\mathcal R$ raising all characters and
counting variables to their $k$th powers. For $f\in q\mathcal R$ put
\[
 \PE(f)=\exp\!\left(\sum_{k\ge1}\frac{\psi^k(f)}{k}\right).
\]
Its inverse on $1+q\mathcal R$ is the plethystic logarithm $\PL$.
We call a coefficient of $\PL Z$ a \emph{primitive coefficient} of $Z$.
The common dependence on mass is encoded by
$H(q,y)=\sum_{n\ge1}[y^n]q^n$. We use $[q^nQ^\gamma]Z$ for coefficient
extraction.

The proof has an orbifold calculation and a stable-pair calculation.
On the cyclic orbifold, splitting at disjoint supports bounds the
denominator of a primitive. The cohomological point and orbifold
series computed by Liu \cite[Thms.~A, B]{Liu} then fix the remaining scalar. The order-two
case of this \emph{equivariant $K$-theoretic} formula is used on each
open Klein-four branch in Part~\ref{kle}. Once these three contributions
are removed, a growth estimate and a threefold point count determine
the primitive on their intersection. On both resolutions a second
frame, given by a tautological line, relates the pair index at fixed
curve class to one at a smaller Euler characteristic. Iteration either
leaves the support or reaches $n=\max_i\beta_i$, where the McKay
transform identifies the pair complex with an orbifold ideal.
These initial values determine the
interior, including classes of arbitrary multiplicity.

\section{The cyclic group}\label{cyc}
Let $G=\mu_r$ act with weights $(1,-1,0,0)$, $r\ge2$. Then
$X=S_r\times\A^2$, where $S_r$ is the minimal resolution of
$\A^2/\mu_r$ and its exceptional curves form an $A_{r-1}$ chain
\cite[\S2.2]{CKM}. The ordinary affine four-space point series is
known in $K$-theory \cite[Thm.~1.1]{KR}. Liu computed both cyclic
point series, on $\oc$ and on $X$, in equivariant cohomology
\cite[Thms.~A, B]{Liu}. The task here is to recover the full character
of the orbifold index and to determine the series of stable pairs
with all multiplicities along the chain.

Write $a=t_3$ for the first translation weight on $\A^2$, so the second
is $w=t_4$. Set $K=[aw]/([a][w])$ and $Q_{ij}=Q_i\cdots Q_j$ for an
interval $[i,j]$ of exceptional curves.
\begin{theorem}\label{cyclic}
For the cyclic action the global orientations above give
\begin{align}
 \PL Z_{\pt}&=K H(q,y)\sum_{1\le i\le j<r}Q_{ij},\label{cycpt}\\
 \PL(Z_{\orb}/Z_0)&=K H(q,y)\sum_{1\le i\le j<r}
                                      (Q_{ij}+Q_{ij}^{-1}).\label{cycorb}
\end{align}
\end{theorem}
We first prove \eqref{cycorb}. Away from the singular plane the
quotient is smooth, where its point contribution cancels that of $Z_0$.
Factorization makes this cancellation a bound on poles. Symplectic
vanishing and the growth in the remaining characters leave a single
scalar for each degree, which the cohomological calculation determines.
We then prove \eqref{cycpt} by lowering the Euler characteristic
at fixed curve class until we reach the saturated face or fall
below the support bound.

\subsection{The orbifold vertex and its mass dependence}\label{orb:mass}
For either group we will first determine the mass dependence of each
orbifold primitive. This requires two descriptions of the same index.
The intrinsic obstruction theory specifies the orientation on $M_v$.
A model by matrices gives coherent sheaves on $M_v$ that we can split
when their supports separate. We compare these descriptions at the
$T$-fixed points.

Let $\widehat G$ be the group of characters of $G$. For a graded
space $V=\bigoplus_{g\in\widehat G} V_g$ set $v_g=\dim V_g$,
$n=\dim V_0$, and $N=\dim V$. Here $0$ denotes the trivial colour.
Let $\rho_j$ be the colour of $x_j$. We write colours additively as
indices and multiplicatively as characters. In $R(T\times G)$ put
\[
 D_j=\C_{t_j^{-1}}\otimes\rho_j^{-1},\qquad
 D'=\bigoplus_{j=1}^{3} D_j,\qquad D=D'\oplus D_4 .
\]
These lines record the tangent characters, dual to the coordinate
functions. For a bundle or representation $B$ write
$\lam B=\sum_k(-1)^k\wedge^kB$.

\begin{lemma}\label{omass}
For either action each coefficient of $\PL Z_{\orb}$ of invariant
rank $n>0$ is $[y^n]$ times a rational function of spatial weights.
The same holds for $\PL Z_0$.
\end{lemma}
\begin{proof}
\emph{The coherent sheaf.}
Let $A_v$ be the space of four operators $X_j$ of colour $\rho_j$ on $V$
and a vector in $V_0$ generating $V$ under these operators, modulo
$\prod_g\mathrm{GL}(V_g)$. The generating condition is open and makes
the change-of-basis action free. The smooth quotient $A_v$ carries the
tautological graded bundle, also denoted $V$. The Hilbert scheme $M_v$
is the zero scheme of the six commutators $[X_i,X_j]$. They form a
section $s$ of the symmetric bundle $E_v=(\wedge^2D\otimes\End V)^G$.
Wedging the two exterior factors and taking the matrix trace defines
its pairing, since $\det D$ is trivial. The Jacobi identity gives
$(s,s)=0$. A maximal isotropic subbundle, or polarization, is
$P_V=((D_4\wedge D')\otimes\End V)^G$.

The action of $s$ by Clifford multiplication on $\wedge^\bullet P_V$
squares to zero. Its even and odd cohomology form a coherent
$\Z/2$-graded sheaf $\mathcal H_V$ on $M_v$
\cite[Lem.~2.16]{KR}. We retain this grading, taking even minus odd
when passing to $G_0^{\mathbb T}(M_v)$. Put
$d_0=\dim(\End V)^G$ and $d_j=\dim(D_j\otimes\End V)^G$
for $1\le j\le3$. The sheaf whose index we will use is
\begin{equation}\label{spin}
 \mathcal F_v=c_v\,\mathcal H_V[N]\otimes\wedge^\bullet(yV_0^\vee),\qquad
 c_v=y^{-n/2}w^{(d_0+\sum d_j)/2}\prod_{j=1}^3t_j^{d_j}.
\end{equation}
Here $[N]$ changes the parity by $N\bmod2$. Indeed $c_v$ is the inverse
square root of the product of the three determinants of the ambient
tangent, $P_V$ and $yV_0^\vee$. Opposite-colour Hom factors pair by
trace in these determinants. The character cover makes $c_v$ a
character of $\mathbb T$, so $\mathcal F_v$ exists before localization.

\smallskip\noindent
\emph{Comparison with the oriented index.}
A solid partition $\pi$ is a finite order ideal in $\Z_{\ge0}^4$.
Its quotient has character $V=\sum_{b\in\pi} t^b\rho(b)$, where
$t^b=\prod_j t_j^{b_j}$ and $\rho(b)=\prod_j\rho_j^{b_j}$.
Since $G\subset T$ is finite abelian, these monomial quotients of
colour ranks $v$ are exactly the reduced isolated points of $M_v^T$
\cite[Lem.~5.5 and \S5.6]{CKM}. Their virtual tangent characters have
zero $T$-fixed part by \cite[Lem.~5.9]{CKM}. We claim that $\mathcal F_v$ and
the intrinsic oriented Hilbert scheme with its insertion give the
same fixed-point contribution, given by
\begin{equation}\label{vertex}
 (-1)^{n+\mu_\pi}\frac{[yV_0^\vee]}{[\mathsf H(V)]},\qquad
 \mathsf H(V)=V_0-(\lam D'\,V^\vee V)^G,\qquad
 \mu_\pi=\#\{(k,k,k,l)\in\pi:k<l\}.
\end{equation}
$\mathsf H(V)$ is a half of the virtual tangent character, meaning
that its sum with its dual gives that character. Indeed the ideal
triangle supplies the framing term $V_0$, and the equivariant Koszul
resolution of the diagonal in the first three directions supplies
$-(\lam D'\,V^\vee V)^G$. The fourth Koszul direction supplies the
dual half.

For the sign, project the commutator derivative to $P_V^\vee$, the
three-coordinate equation space. Its fixed cokernel controls the
orientation sign \cite[Prop.~2.30]{KR}. The fixed part of the
three-coordinate Koszul complex has vanishing $\Ext^2$ and has
$\Ext^3$ of dimension $\mu_\pi$ \cite[Prop.~4.5, Lem.~4.6]{KR}.
Its last term is $w\End V$. Exactness at the preceding term
therefore gives fixed cokernel dimension
$\dim\bigl(((w\End V)^G)^T\bigr)-\mu_\pi$ for the projected derivative.
Indeed $T$-weight zero is already $G$-invariant since $G\subset T$.
Replacing the complementary matrix half by
$\mathsf H(V)$ exchanges the moving part of $w\End(V)^G$ with
its dual, adding parity $d_0-\dim\bigl(((w\End V)^G)^T\bigr)$.
The parity shift in \eqref{spin} cancels $d_0$ since
$d_0\equiv N\bmod2$, and the exterior mass gives $(-1)^n$.
To compare with intrinsic determinant evaluation, scale the fourth
operator and the map from $\OO$ by a parameter. The trace-free
endomorphism complex on the quotient stack is the invariant summand
of the ordinary family. The ideal triangle removes the scalar
endomorphisms on both sides and invariants are exact.
Choose quotient volume by descent, so the Serre traces agree up to the
factor $1/|G|$ in integration. Transport evaluation along the positive
real rescaling between these trace forms. At the split endpoint we use
the plus choice in \cite[Rem.~4.4]{CZZ} on the sheaf half. Order the
frame and its Serre dual by the two triangles in (4.4) of that paper.
At zero frame map these triangles split, so their determinant
isomorphism is evaluation of the frame against its dual. This is
the transfer used for ordinary points in \cite[Lem.~3.5]{Liu}.

Here is the parity comparison for the two groups. Put
$p=\rk P_V=d_1+d_2+d_3$, $d_4=d_0$. Orient the matrix presentation
by the ambient tangent and the positive subbundle $P_V$, as in
\cite[eqs.~(18)--(20)]{Liu}. Its normalized Clifford module has even
vacuum in $\wedge^\bullet P_V^\vee$. Exterior duality gives the
grading $[p]$ on $\wedge^\bullet P_V$ \cite[Ex.~2.15]{KR}.
In the diagonal Koszul resolution first take the isotropic quotient
with terms in degrees $0,1,2$ given by $\End V$, $D\otimes\End V$,
and $\wedge^2 D'\otimes\End V$, taking invariants throughout.
Relative to the matrix orientation this exchanges the degree-zero and
degree-one terms with their trace duals. Their ranks give the sign
$(-1)^{d_0+p+d_4}$. Passing to the three-coordinate quotient for the
spectral orientation exchanges $D_4\otimes\End V$ with its third
exterior dual, of invariant rank $d_4$. The two determinant
comparisons in \cite[Lemmas~4.14--4.15]{Liu} are stated for the
cyclic action. For Klein four, apply the invariant projection to the
same two Koszul diagrams. Over $\C$ the projection is exact, so
preserves the ideal triangles. The wedge-trace pairing identifies
each character summand with the dual of the inverse-character
summand. Its invariant restriction is therefore still perfect.
The fixed cokernel above is unchanged by the projection. Thus the
following rank calculation also compares the two global
orientations for Klein four. Each exchange of a rank-$e$ summand gives
$(-1)^e$ by \cite[Prop.~B.2]{CZZ}. Including exterior duality, the
parity on $\wedge^\bullet P_V$ is
\[
 \underbrace{p}_{\text{exterior duality}}
 +\underbrace{(d_0+p+d_4)}_{\text{first exchange}}
 +\underbrace{d_4}_{\text{second exchange}}
 \equiv d_0=\sum_g v_g^2\equiv N \pmod2.
\]
This recovers the cyclic sign of \cite[Cor.~4.16]{Liu}. For the
Klein trivial-colour box $p=0$, $d_0=1$, so the matrix and spectral
orientations have opposite signs. With the degree sign the intrinsic
weight is $-[y]/[w]$, as in \eqref{vertex}. Combined with the fixed
Koszul calculation, the comparison identifies the two indices by
localization on the actual Hilbert fixed points.

\smallskip\noindent
\emph{Two framings.}
Write $f_v(y)=[\prod_g q_g^{v_g}]\PL Z_{\orb}$. To separate the
dependence on the mass we prove the identity
\begin{equation}\label{orb:two-masses}
            [y_2^n]f_v(y_1)=[y_1^n]f_v(y_2).
\end{equation}
Replace the single generator by two colour-zero generators of
framing-torus characters $\xi_1,\xi_2$, with independent masses
$y_1,y_2$. The ambient matrix construction now parametrizes
jointly generating vectors, and its commuting locus is the
$G$-graded Quot scheme for $\OO_{\A^4}^{\oplus2}$ of graded rank $v$.
Use the same Clifford construction, replacing the mass factor by
$\prod_{j=1}^2 y_j^{-n/2}\wedge^\bullet(\xi_j y_j V_0^\vee)$.
The frame determinants cancel as in \eqref{spin}. The index is Laurent
in $l^{1/2}$, $l=\xi_2/\xi_1$, by the following properness argument
as in \cite[Props.~5.5--5.6]{KR}. The graded scheme is open and
closed in the $G$-fixed locus of the ordinary Quot scheme, whose
support morphism to $\Sym^N\A^4$ is proper. This affine base maps
finitely to the elementary symmetric functions of the $N$ values
of each coordinate separately. Proper pushforward followed by a
graded free resolution on that affine space leaves only spatial
weights in the denominator. The framing torus acts trivially on the
base, and its common scalar acts trivially after normalization.

A framing-fixed quotient splits by $\xi_1,\xi_2$ into two rank-one
quotients with graded characters $V,W$, after removing their framing
characters. The cross terms between the two blocks will determine the
limits of the index as $l\to0,\infty$.
For the moving cross terms set
$C=(\lam D'\,V^\vee W)^G$, $D_0'=(\lam D'\,W^\vee V)^G$.
These have rank zero. In cyclic type one spatial colour is trivial. In Klein type $(1-\rho_1)(1-\rho_2)(1-\rho_3)=0$ in $R(G)$,
as $\rho_3=\rho_1\rho_2$ and $\rho_i^2=1$. Since
$(D_0')^\vee=-w^{-1}C$, their determinants agree. The two diagonal
indices in \eqref{vertex} are multiplied by
\[
 (-1)^{n_1+n_2}
 \frac{[l y_2 V_0^\vee][l^{-1}y_1 W_0^\vee]}
      {[l(W_0-C)][l^{-1}(V_0-D_0')]},\qquad
 n_1=\dim V_0,\quad n_2=\dim W_0 .
\]
Indeed the fixed projected differentials split by framing weight,
the off-diagonal ambient gauge ranks occur in opposite ordered pairs,
and the two extra exterior masses give the displayed parity.
For any virtual character $B$, the leading coefficients of $[lB]$
at $\infty,0$ are $(\det B)^{1/2}$ and
$(-1)^{\rk B}(\det B)^{-1/2}$ after removing the powers of $l$.
The cross factor thus has limits $y_2^{n_1/2}y_1^{-n_2/2}$ and its
inverse. A Laurent polynomial bounded at both ends is constant.
The two limits of the generating series are products of the ordinary
one-frame series with these monomial rescalings. Taking $\PL$,
which commutes with these monomial rescalings, gives
\eqref{orb:two-masses}. Thus $f_v(y)/[y^n]$ is independent of $y$.

For ordinary points, distinct toric vertices of $X$ have disjoint
support. The intrinsic orientations multiply on these vertices
\cite[Prop.~3.6]{Liu}. The component sign $(-1)^n$ also multiplies,
since $n$ is the sum of the chart lengths. It supplies the
$(-1)^n$ in the rank-one counting convention of \cite[(1)]{KR}.
Applying the rank-one case of
\cite[Thm.~1.1]{KR} on each smooth affine fourfold chart therefore gives
\begin{equation}\label{points}
 \PL Z_0=H(q,y)\sum_{p\in Y^T}
 -\frac{[uv][vz][zu]}{[u][v][z][w]},
\end{equation}
where $u,v,z$ are the local coordinate characters and $uvzw=1$.
\end{proof}

In particular, if $g_v(y)$ denotes a primitive coefficient for either
the orbifold or its normalization by $Z_0$, then at generic spatial
weights
\[
                  g_v(y)=\frac{[y^n]}{[w^n]}\,g_v(w).
\]
This identity follows from the two framings and \eqref{points}.

\subsection{Factorization over the coarse space}\label{orb:factor}
The individual weights in \eqref{vertex} have many poles. To bound
the poles left after summing, we will realize each primitive as the
index of a coherent class on $S=\A^4/G$. If this class is supported
on a smaller locus, a finite pushforward of that locus to affine
space bounds the denominator by the weights of the target.

Here and below the Euler character of an affine coherent sheaf is
its localized pushforward. If $A\simeq\A^m$ is a representation
with nontrivial coordinate function characters $b_j$ and origin
$i_0$, concentration and the Koszul resolution give
\[
 \chi_{\mathbb T}^{\mathrm{loc}}(A,E)=
 \frac{\sum_j(-1)^j[H^j(\mathbf L i_0^*E)]}{\prod_{j=1}^{m}(1-b_j)} .
\]
The numerator is the class of the derived fibre in $R_{\Q}(\mathbb T)$.
We may first push a class properly to $A$ and apply this formula.
It works even when individual weight spaces of global sections are
infinite dimensional, as happens for weight zero on the volume torus.

For a quotient algebra $B$ in $M_v$, its invariant algebra $B^G$
is a length-$n$ quotient of $\OO_S$. Define
\[
 h_v:M_v\longrightarrow\HH^n S\longrightarrow\Sym^n S,\qquad
 B\longmapsto\operatorname{Spec}B^G\longmapsto
 [\operatorname{Spec}B^G]_{\mathrm{cycle}} .
\]
Write $\mathcal S_v$ for the pushforward of $\mathcal F_v$ along
$h_v$, taking all higher direct images with their total parity.
For $n_1+n_2=n$, let $U_{n_1,n_2}\subset\Sym^{n_1}S\times\Sym^{n_2}S$
be the open of cycles with disjoint support, and let $a_{12}$ add them.
The factorization needed here is an isomorphism of $\mathbb T$-equivariant
graded coherent sheaves on this open,
\begin{equation}\label{orb:factor-map}
 a_{12}^*\mathcal S_v\ \cong\
 \bigoplus_{\substack{v'+v''=v\\v'_0=n_1,\ v''_0=n_2}}
    \left.(\mathcal S_{v'}\boxtimes\mathcal S_{v''})\right|_{U_{n_1,n_2}} .
\end{equation}
The maps for three disjoint cycles must agree in the two orders
of splitting. Interchanging the two cycles must act by the graded
switch, which contributes a minus sign when two odd factors cross.
\begin{lemma}\label{block}
For both group actions, the sheaves $\mathcal S_v$ admit compatible
factorizations \eqref{orb:factor-map}. There are classes
$\mathcal G_v\in G_0^{\mathbb T}(S)$ whose localized Euler
characters satisfy
\[
       f_v(y)=\chi_{\mathbb T}^{\mathrm{loc}}(S,\mathcal G_v).
\]
These classes restrict compatibly on opens where the normalized
sheaves and their factorization maps agree, for the indices occurring
on the open.
\end{lemma}
\begin{proof}
\emph{The factor for two ordered blocks.}
Given two quotient modules $V,W$ with disjoint coarse supports,
the subscheme they define together is their disjoint union. To
lift this splitting to their normalized sheaves, we compute the
extra Clifford factor of the off-diagonal matrices. Let
$C^k_{VW}=(\wedge^kD\otimes\Hom(V,W))^G$ and
$P_{VW}=((D_4\wedge D)\otimes\Hom(V,W))^G$.
The off-diagonal Koszul complex $C^\bullet_{VW}$ computes the
$G$-invariant derived Hom between the two modules over
$\C[x_1,x_2,x_3,x_4]$. Its differential is the alternating sum of
$f\mapsto X_{j,W}f-fX_{j,V}$ in the four directions. The supports
upstairs are disjoint, so the complex is exact. Thus
$N_{VW}=C^1_{VW}/C^0_{VW}$ injects into $C^2_{VW}$ by the
commutator derivative, with annihilator $N_{WV}$ in its trace dual.
The two ordered $N$'s are the normal to the direct-sum map of matrix spaces, since
off-diagonal gauge variations remove $C^0$ and frame variations split.
On linear slices transverse to the gauge orbits the diagonal commutators
have no linear terms in the off-diagonal entries. The Clifford comparison
of \cite[Assumption~2.22, Lemmas~2.24--2.27]{KR} therefore applies.
In the polarization $C^2_{VW}=P_{VW}\oplus P_{WV}^\vee$ the additional
factor is the spinor line killed by Clifford multiplication by the
normal image. It is
\[
                  L_{VW}=\det N_{VW}\otimes\det P_{WV}.
\]
Indeed, wedge by $N_{VW}$
requires its top exterior power and contraction by its annihilator
removes the complement. The resulting parity is
$\rk N_{VW}+\rk P_{WV}$ modulo two. The ranks are equal, since
$D_4$ is colour-neutral and the three spatial colours are preserved
as a multiset under inversion. Thus this line is even.

\smallskip\noindent
\emph{The switch and the three-block compatibility.}
The determinant gives a line for each ordered pair. To obtain
\eqref{orb:factor-map} with its required symmetries we must choose
generators of these lines compatibly. Put $H_j=(D_j\otimes\Hom(V,W))^G$
with the spatial weight suppressed, $j=1,2,3$, and
$H_0=\Hom_G(V,W)$. Taking the quotient determinant in $N_{VW}$
cancels the underlying Hom lines against the trace-dual lines of $P_{WV}$.
The remaining character is $c_vc_{v'}/c_{v+v'}$ by \eqref{spin}.
On separated fourth spectra let $s_j(f)=X_{4,W}f-fX_{4,V}$ act on
$H_j$, including $j=0$. In the determinant coordinates just described,
the projection induced by $N_{VW}\hookrightarrow C^2_{VW}$ has
\begin{equation}\label{orb:sylvester}
  \det(N_{VW}\longrightarrow P_{VW})
          =\frac{\det s_1\,\det s_2\,\det s_3}{\det s_0},
\end{equation}
up to the fixed ordering of the determinant factors.
Indeed eliminating the fourth gauge arrow gives the denominator and
the other three arrows give their fourth commutators. For example,
in cyclic order three let the two blocks have bases $\{1\}$ and
$\{1,x_1\}$, with fourth coordinates $s,t$. The third and gauge
determinants cancel, and exactly one directed arrow connects the
first block to a nontrivial colour of the second. The resulting
factor is $t-s$. Thus retaining the order of the Hom spaces already
matters for these two quotients. Equation~\eqref{orb:sylvester}
fixes the determinant generator using
interlaced top forms $\bigwedge_\nu(f_\nu\wedge f_\nu^\vee)$ for the
trace-dual Hom spaces. The generator itself, defined in the quotient
determinant, extends over the whole disjoint locus. Upon interchange the
Sylvester operators become negative transposes, with the inverse colours
permuted. The interlaced volume contributes
$(-1)^{\sum_{j=1}^3\dim H_j}$. The combined sign is $(-1)^{\dim H_0}$.

The determinant generators multiply under further splitting since both
their projection determinants and the interlaced even pairs multiply.
Translating the fourth operators of the individual blocks by independent
variables extends the identity from separated spectra to arbitrary
disjoint blocks, also over nonreduced bases, since the separation resultants
are monic up to sign in the translation differences. The shifts in
\eqref{spin} contribute $(-1)^{\dim V\dim W}$ on interchange.
Fix an ordering of the colours and put
$b(v,v')=\sum_{g<h}v_gv'_h$, where $v,v'$ are the ranks of $V,W$.
Since
\[
 b(v,v')+b(v',v)
       =(\dim V)(\dim W)-\sum_g v_gv'_g,\qquad
 \sum_gv_gv'_g=\dim H_0 ,
\]
multiplication by $(-1)^{b(v,v')}$ in the ordered isomorphism
cancels the remaining switch sign. Bilinearity of $b$ preserves
associativity, and exterior powers of the mass factor already
respect the graded switch.

\smallskip\noindent
\emph{Passage to the symmetric product.}
The invariant quotient algebra is a length-$v_0$ quotient of $\OO_S$.
The full graded quotient is a quotient of the finite cover algebra
tensored with this invariant quotient. Ideal kernels cut out a closed
locus in a relative Grassmannian over $\HH^{v_0}S$. Composing with
the projective Hilbert--Chow morphism proves that $h_v$ is proper.
On the ordered disjoint open of $\Sym^{n_1}S\times\Sym^{n_2}S$ the
coarse idempotents split the quotient. The two graded ranks are locally
constant. Thus the base change of the support morphism is the disjoint
union over $v'+v''=v$, $v'_0=n_1$, $v''_0=n_2$, of the two-block
support morphisms. Flat base change and K\"unneth identify the pullback
of the pushed-forward super-sheaf with the direct sum of the external
products over these splittings, taking higher direct images in total
parity. This gives \eqref{orb:factor-map}, the isomorphism required
in \cite[Def.~3.5, (10)]{Thimm}.

The allowed indices are those with $M_v\ne\varnothing$ and $v_0>0$.
They form a factorization index set by \cite[Lem.~3.3]{Thimm}
and are closed under addition because one can translate two
quotients apart along $x_4$. Thimm's factorization theorem and its
Euler-characteristic form \cite[Thm.~3.22, Cor.~3.25]{Thimm}
now give the classes $\mathcal G_v$. To see the Euler-characteristic
formula on the volume torus, take a finite equivariant map to affine
space (use the invariant coordinate powers and $x_4$). A $k$-cycle
permuting external factors has graded trace $\psi^k$ on the derived
fibre numerator. On each coordinate it replaces $1-b_j$ in the
Koszul denominator by $1-b_j^k$, since the eigenvalues of the cycle
are the $k$th roots of unity. Averaging over permutations gives
the plethystic exponential with these localized Euler characters.

For the open comparison we use the restriction argument of
\cite[proof of Thm.~3.57]{Thimm} with the graded ranks as explicit
indices. The complex there is indexed by partitions of a total
degree into allowed degrees. A term with an absent degree vanishes
on the open. The isomorphisms of the two coherent systems identify
the surviving external products and their splitting maps. Formation
of this complex and passage to its supported class on the small
diagonal commute with open restriction. This yields compatible
choices of primitive classes for the comparison opens below. We
make the comparison before taking Euler characters.
\end{proof}

\subsection{Comparing the sheaves on the free charts}\label{orb:charts}
On an open where a subgroup acts freely, its quotient has fewer
colours. Restriction of quotient algebras alone gives the correct
classical Hilbert scheme there. To compare the primitive classes of
Lemma~\ref{block} we must also identify the sheaves and their
disjoint-support maps. We do this first for a free $\mu_r$-action.
Keeping a residual grading in the calculation gives the chart with
stabilizer of order two used in Part~\ref{kle}.
\begin{lemma}[Removing a free cyclic factor]\label{lem:free-chart}
On $x_1^r\ne0$ for the cyclic action, the normalized Clifford system,
with its disjoint-support maps, restricts to the ordinary system in
coordinates $(x_1^r,x_2x_1^{1-r},x_3,x_4)$. The same statement holds on $x_2^r\ne0$. On $x_i^2\ne0$ for the Klein action the
comparison is with the residual order-two system in coordinates
$(x_i^2,x_k/x_i,x_j,x_4)$, with $\{i,j,k\}=\{1,2,3\}$ and the
middle two coordinates odd. The systems on the right are restricted
to their first coordinate being invertible.
\end{lemma}
\begin{proof}
First take $G=\mu_r$. The operator for $x_1$ maps each multiplicity
space to the next. When it is invertible the common rank is some
$m$. On this open of the smooth matrix space use the first $r-1$
forward arrows to identify the multiplicity bundles. Write $U,R$
for the forward and reverse arrows on the closing edge. The remaining
gauge group is $\mathrm{GL}_m$ acting by simultaneous conjugation.
The four ordinary quotient coordinates will be represented by
$U,R,A,B$, where $A$ and $B$ are the averages of the third and fourth
loops. To exhibit the normal directions, put
$\lambda_s=1-(s+1)/r$, the internal reverse arrows and the loops have
coordinates
\[
  \lambda_s UR+(1-\lambda_s)RU+F_s,\qquad
  A+G_s,\quad B+J_s,qquad \sum G_s=\sum J_s=0.
\]
The internal edges are $0\le s<r-1$, and the loops include the last
vertex. Here $F_s,G_s,J_s$ are deviations from the displayed
expressions with all deviations zero. On the commuting locus the
successive $12$ equations give the common reverse matrix $UR=RU$,
and the $13,14$ equations give equality of the loops. Thus
$F=G=J=0$.
Along this locus the framing is cyclic exactly when it is cyclic for $U,R,A,B$,
since the closing forward arrow is invertible.

\smallskip\noindent
\emph{Comparison of the isotropic sections.}
We need an isometric inclusion of the ordinary equation bundle in
the coloured bundle such that projection of the coloured section
agrees with the ordinary section modulo the square of the normal
ideal. This is the formal comparison required in
\cite[Assumption~2.22]{KR}. Write $D_{ab}$ for an entry in the ordinary commutator equation space,
indexed by $1\le a<b\le4$. Embed the ordinary equation bundle in the coloured one by repeating
$D_{12}/r,D_{34}$ on all vertices. For $l=3,4$ place $D_{1l},D_{2l}$
on the closing edges, zero on internal forward edges, and
\[
 \lambda_s(UD_{2l}+D_{1l}R)+(1-\lambda_s)(D_{2l}U+RD_{1l})
\]
on internal reverse edges. This preserves the fourth polarization
and the wedge-trace form, since complementary edge entries pair only
on the closing edges. The image of the ordinary section is the
coloured section at $F=G=J=0$. Put $\Delta G_s=G_s-G_{s+1}$. The
adjoint projection cancels the additional terms
$UG_{r-1}-G_0U$ and $RG_0-G_{r-1}R$ in the closing $13,23$
commutators using
$\sum\lambda_s\Delta G_s=G_0$ and
$\sum(1-\lambda_s)\Delta G_s=-G_{r-1}$, and the same holds for $J$.
In particular, the only quadratic correction needed in the diagonal
equations is visible in
\[
 (\operatorname{pr}s)_{12}=[U,R],\qquad
 (\operatorname{pr}s)_{34}=[A,B]+\frac1r\sum_s[G_s,J_s],
\]
where $\operatorname{pr}$ is the trace adjoint of the inclusion.
Thus the sections agree modulo $(F,G,J)^2$ on the ambient space.
The transverse derivative
split-injects by the successive differences of $F$ with zero
end values and by $\Delta G,\Delta J$. This verifies the
formal-coordinate and normal hypotheses of
\cite[Assumption~2.22 and Lemmas~2.24--2.27]{KR}.

\smallskip\noindent
\emph{The transverse determinant.}
For the coherent sheaves to agree, the extra spinor line must
cancel the ratio of normalization characters in \eqref{spin}.
In the complementary equation bundle the normal image meets the
fourth polarization precisely in the $J$-directions. Its Clifford
annihilator line is their determinant. After factoring their top
wedge, the other directions are a graph over the dual polarization
and have invertible degree-zero projection. Thus the line has
character $w^{-(r-1)m^2}$ and parity $(r-1)m^2$. Equivalently one
shifts the complementary spin module by this parity before using
the positive-normal comparison of \cite[Lem.~2.25]{KR}. The normalization
ratio, coloured divided by ordinary, is $w^{(r-1)m^2}$, and the
difference of parity shifts is $(r-1)m$. This identifies the
normalized super-sheaves.

\smallskip\noindent
\emph{Compatibility on disjoint supports.}
There are two maps on the spinor lines of ordered disjoint blocks
$V,W$, obtained by splitting the blocks before or after eliminating
the redundant arrows. Write $N^{\rm ch}_{VW},N^{\rm col}_{VW}$
for the off-diagonal normal bundles of block sum in the ordinary
chart and the coloured model. The transverse coordinates give
\[
 0\longrightarrow N^{\rm ch}_{VW}\longrightarrow N^{\rm col}_{VW}
  \longrightarrow D_{VW}=F_{VW}\oplus G_{VW}\oplus J_{VW}
  \longrightarrow0.
\]
Here each subscript specifies the ordered Hom space. Let $P'_{WV}$
be the corresponding quotient of fourth polarizations in the
opposite order. The normal derivative embeds $J_{WV}$ in $P'_{WV}$.
By the Clifford composition rule \cite[Lem.~2.26]{KR} and the
determinant sequence, the transition compares
$\det D_{VW}\otimes\det P'_{WV}$ with
$\det(J_{VW}\oplus J_{WV})$. In bases adapted to the two $J$'s,
cancel their top wedges. The exterior-duality contraction on the
remaining wedges is the determinant of the map
\[
 D_{VW}/J_{VW}\longrightarrow (P'_{WV}/J_{WV})^\vee
\]
given by the wedge-trace pairing with the normal derivative.
In the relative off-diagonal variables
the nonclosing gauge eliminations are successive differences,
the reverse-arrow substitutions are triangular with unit diagonal,
and loop averaging has constant determinant. After cancelling the
$J$ determinants the opposite polarization has representatives
given by the sum-zero $34$ entries and the internal reverse $24$
entries with closing entry zero. In the first pairing the matrix is
$F\mapsto(F_{s-1}-F_s)_{s=0}^{r-1}$ with both end values zero.
Dropping the last output coordinate gives a triangular matrix of
determinant $\pm1$. In the second pairing $\Delta$ sends
$(G_0,\ldots,G_{r-1})$, with sum zero, to its $r-1$ forward
differences. Its determinant in the first $r-1$ input coordinates is
$r$. Tensor these matrices with the ordered Hom spaces. The closing
operator $U$ occurs only in shears of the other coordinates.
The two compositions therefore differ by a nonzero scalar depending
only on the ranks. Associativity and the corrected block switch
make this a symmetric multiplicative two-cocycle. It can be removed
by rescaling each degree, since the associated commutative extension
of the rank monoid by $\mathbb C^*$ is cancellative and its group
completion splits by lifting a basis of the generated lattice.
This makes the chart isomorphism compatible with factorization.

\smallskip\noindent
\emph{The residual order-two action.}
On $x_i^2\ne0$ in the Klein case let $G_{\mathrm f}=\ker\rho_j$ and
$G_{\mathrm{res}}=\ker\rho_i$. Then $G=G_{\mathrm f}\times G_{\mathrm{res}}$.
The first involution acts freely, and the quotient by it retains the
$G_{\mathrm{res}}$-grading.
Apply the preceding calculation with $r=2$ and coordinate order
$(x_i,x_k,x_j,x_4)$. If necessary, multiply one of the first
three coordinates by $-1$ to make this permutation
volume-preserving. This leaves the torus characters and the
fourth-axis polarization unchanged.
In this order $U,B$ are even, $R,A$ are odd,
and $F,G,J$ have parities odd, odd, even. Apply the Clifford comparison
to the invariant equation and normal bundles themselves. The trace
pairing on them is nondegenerate by the character decomposition.
The displayed differences and pivots are homogeneous, so the projected
section and split normal calculation apply on each ordered graded Hom
space. In residual ranks $u_0,u_1$ put $d=u_0^2+u_1^2$, $e=2u_0u_1$.
For the full grading $(d_0,d_i,d_j,d_k)=(2d,2d,2e,2e)$. With
$c_{\mathrm{full}}$ and $c_{\mathrm{res}}$ the two normalization
characters, substitution into \eqref{spin} gives
\[
 c_{\mathrm{res}}=y^{-u_0/2}w^{d+e}(t_i^2)^d(t_jt_k/t_i)^e,\qquad
 \frac{c_{\mathrm{full}}}{c_{\mathrm{res}}}=w^d,\qquad
 \det J=w^{-d}.
\]
The characters cancel. The normal parity is $d$, which equals
$u_0+u_1$, the difference of grading shifts, modulo two. In the
determinant map above the odd $F,G$ spaces pair with their opposite
odd Hom spaces, and the even $J$ factors cancel. The difference
matrices have the same nonzero pivots on each homogeneous Hom
space. Their determinant depends only on the residual ranks of
the two blocks. The same cocycle rescaling works in the lattice
generated by the residual rank monoid in $\Z^2$. This verifies the
compatibility of the disjoint-support maps on each branch required
by \cite[Def.~3.56, Thm.~3.57]{Thimm}.
\end{proof}

\subsection{Determination of the cyclic orbifold series}\label{orb:cyclic}
\begin{proof}[Proof of \eqref{cycorb}]
Write $F_{n,\gamma}=[q^nQ^\gamma]\PL(Z_{\orb}/Z_0)$. The argument
has three steps. The free charts bound its denominator, a vanishing
and a boundedness calculation force a single spatial factor, and
Liu's cohomological calculation determines its scalar.

\smallskip\noindent
\emph{The denominator.} We show that
$(1-a)(1-w)F_{n,\gamma}$ belongs to the Laurent character ring
$R_{\Q}(\mathbb T)$.
On the free locus the colour vector is regular, $v=n\delta$, where $\delta=(1,\ldots,1)$. In
regular degree subtract from $\mathcal G_v$ the proper pushforward
from $X$ of
\begin{equation}\label{pointclass}
             [y^n]\,w\,\lam(\wedge^2\Omega^1_Y)
\end{equation}
pulled back along $X\to Y$. Its character is the point primitive by
\eqref{points}. On $x_1^r\ne0$ the two classes agree by
Lemmas~\ref{block} and~\ref{lem:free-chart}. On the full ordinary
affine comparison chart before inverting $x_1^r$, equality with
\eqref{pointclass} follows from equality of characters, since its
equivariant coherent $K$-group is the representation ring.
For a nonregular index the primitive has zero restriction there
by the support assertion in \cite[Rem.~3.24]{Thimm}, applied to the
regular subsemigroup. Indeed on the open every quotient has regular
rank, every $m\delta$ occurs there, and the difference of two regular
indices, when admissible, is regular. This also verifies the index
condition for the open comparison of Lemma~\ref{block}.
Localization for coherent $K$-groups therefore represents the
difference by a class supported on $x_1^r=0$.
The invariant algebra there is finite over
$x_2^r,x_3,x_4$. Coherent localization and finite pushforward thus
give possible denominator $(1-t_2^r)(1-a)(1-w)$. Interchanging the
axes gives the same bound with $1-t_1^r$. The extra factors are coprime.

\smallskip\noindent
\emph{The spatial factor.} We next prove that
$[a][w]F_{n,\gamma}/[aw]$ is independent of the spatial weights.
On the symplectic subtorus $t_1t_2=aw=1$, every nonempty solid partition
has negative trivial multiplicity in the tangent half, as in
\cite[proof of Prop.~5.1]{KR}. A weight restricting trivially there has equal
first and second exponents, hence has trivial cyclic colour. Invariant
projection preserves this multiplicity, giving a zero in \eqref{vertex},
on either square-root lift. The point numerator contains $[t_1t_2]$
on every chart and the remaining chart denominators are generically
nonzero there. The vanishing survives Adams operations. Consequently
$J=[a][w]F_{n,\gamma}/[aw]$ is Laurent.

Keep $a,t_2$ fixed and vary $t_1$. At zero or infinity the growth
exponent of a bracket is half the absolute slope of its weight.
The slopes of the mass cancel those of the frame in \eqref{vertex}.
The self-Hom term has neutral factor $1-a^{-1}$ and hence zero
signed sum of absolute slopes. Each summand is bounded at both ends.
On a point chart the spatial weights are $u,v,a$ with $uv=t_1t_2$,
so numerator and denominator in \eqref{points} have equal slope sums.
These estimates persist under products and Adams operations. Since
$[a][w]/[aw]$ also has finite nonzero limits, the Laurent polynomial
$J$ is independent of $t_1$, and likewise of $t_2$.
A determinant-one interchange of the two translation coordinates
preserves the global orientation since it lies in the connected group
$\mathrm{SL}_2$ acting on that plane. Thus $J$ is symmetric in $a,w$,
and is independent of both since $w=(t_1t_2a)^{-1}$.
By Lemma~\ref{omass}, $F_{n,\gamma}=K[y^n]c_{n,\gamma}$ for a scalar
$c_{n,\gamma}$.

\smallskip\noindent
\emph{The scalar.} Write $t_j=e^{\epsilon\lambda_j}$,
$y=e^{\epsilon m}$ with $\sum_j\lambda_j=0$, and let $\epsilon\to0$.
The factor $K[y^n]$ tends to
$n m(\lambda_3^{-1}+\lambda_4^{-1})$, also after every Adams
operation. Equivariant virtual Riemann--Roch and localization
\cite[Thms.~6.1, 7.1, 7.3]{OT}
give the cohomological index in this limit. Equivalently in the
localized vertex one takes the leading factors $[e^{\epsilon u}]\sim\epsilon u$.
Here the fixed loci are proper and reduced, and the insertion rank
equals the rank of the half. Liu's cohomological point and cyclic
orbifold formulas \cite[Cor.~3.10, Thm.~5.14]{Liu}, in the same degree
sign, have precisely this primitive for $\gamma=\pm\alpha_{[i,j]}$,
and zero otherwise, where $\alpha_I$ denotes an indicator vector.
Taking the plethystic logarithm in the counting variables therefore
gives $c_{n,\gamma}=1$ on the signed interval classes and zero on all
other classes, including $\gamma=0$. This proves \eqref{cycorb}.
In particular the transverse $r=2$ series on a Klein-four branch
is now known at generic weights.
\end{proof}

\subsection{Initial values on the resolution}\label{pairs:face-section}
We now turn from quotients on the orbifold to stable pairs on $X$.
Their invariants will be determined by a recurrence in $n=\chi(F)$.
For a fixed nonzero class $\beta=\sum_j\beta_j[C_j]$, the recurrence
can stop at $n=\max_j\beta_j$. The initial value there comes from an
isomorphism of moduli spaces. We prove it for both groups.

Let $R_j$ denote the character-$j$ line bundle in the pushforward of
the universal cluster algebra on $Y$, and also its pullback to $X$.
In particular $R_0=\OO_X$. Polynomials of colour $j$ generate $R_j$.
For a cyclic group the positive-dimensional fibres of $X\to S$ are
reduced chains of projective lines. Indeed, for $a=x_1^r$, $b=x_2^r$, $c=x_1x_2$ the minimal resolution
of $ab=c^r$ has charts $(u,v)$ indexed by $0\le k<r$, with
$(a,b,c)=(u^{k+1}v^k,u^{r-k-1}v^{r-k},uv)$. The fibre ideal is
$(uv)$ on the inner charts and $(u)$ or $(v)$ on the two end charts. The surface McKay
intersection pairing gives $\deg_{C_i}R_j=\delta_{ij}$
\cite[\S6, following Prop.~6.4]{IN}.

For the Klein group, first fix the fourth coordinate and work on $Y$.
On the cluster chart with basis $1,x_1,x_2,x_3$, the quotient
$u_i=x_jx_k/x_i$ is the ratio of two sections of the same character
line, where $\{i,j,k\}=\{1,2,3\}$. Multiplication gives
$x_i^2=u_ju_k$ and $x_1x_2x_3=u_1u_2u_3$. These four invariant
monomials generate the invariant algebra. The ideal of the central
fibre is therefore $(u_1u_2,u_2u_3,u_3u_1)$. The outer chart in
which $x_jx_k$ replaces $x_i$ has coordinates $x_j^2,x_k^2,u_i^{-1}$.
These charts cover the cluster space. If $x_i$ vanishes in a
cluster algebra, $x_jx_k$ must span its character line, so $x_j$
and $x_k$ are both nonzero. Otherwise the three $x_i$ themselves
give a basis together with $1$. The outer chart completes the
$u_i$-axis to $C_i\simeq\mathbb P^1$. On the overlap the $i$th frame
changes by $x_jx_k=u_ix_i$, while the other two frames agree.
This proves $\deg_{C_i}R_j=\delta_{ij}$ also in this case. Above a
nonzero point of the $x_i^2$-axis the fibre is a line of class
$[C_j]+[C_k]$, since on $u_i=0$ it specializes by $u_ju_k=x_i^2$
to $C_j\cup C_k$. Write $\alpha_I=\sum_{j\in I}[C_j]$. The
connected reduced subcurves of the fibres thus have indicator classes
$\alpha_I$, indexed by intervals in the cyclic chain and by nonempty
subsets of the three Klein curves.

\begin{lemma}[The saturated face]\label{face}
For a rank-one stable pair, $0\le\beta_i\le n$. For each $i$, retain
in $Z_{\pt}$ just the terms with $\beta_i=n$ and in $Z_{\orb}$ just
those with $\gamma_i=n$. These restrictions agree in the orientations
of the introduction. Every orbifold exponent retained in this way is
effective. The same assertions hold for their plethystic logarithms.
\end{lemma}
\begin{proof}
\emph{Which pairs can occur on the face?}
Write $\OO_Z$ for the image of the section $\OO_X\to F$. The image
of $\OO(S)\to H^0(Z,\OO_Z)$ is a finite-dimensional algebra since
$Z$ is proper. Multiplication by a composition series of ideals
filters $\OO_Z$. Each nonzero quotient is generated by a coarse
function and annihilated by a coarse maximal ideal, so is $\OO_D$
for a subscheme $D$ of a single scheme-theoretic fibre. That fibre is
reduced and has dimension at most one. Removing the finite-length
part of $\OO_D$ gives the structure sheaf of a union of reduced
curves. Each connected component has Euler characteristic one, as
the normalization sequence shows even at the central triple point,
where the three values have to agree. Each component contributes
at most one to $\beta_i$. Additivity of $\chi$ and of the curve
cycle, followed by adding the length of $\operatorname{coker}(\OO_X\to F)$,
gives the bound. Equality forces the section to be surjective.
Every nonzero piece is then $\OO_D$ for a connected reduced subcurve
with $i$ in its indicator class.

\emph{Which quotients can occur on the same face?}
For a $G$-graded quotient algebra $A$, multiply $A$ by a composition
series of ideals of $A^G$. A successive quotient is a cyclic module
with its specified generator, which we call a pointed quotient. Its
invariants have dimension one, since $(JA)^G=J$ for an ideal
$J\subseteq A^G$. The condition $\gamma_i=n$ means $\dim A_i=2n$.
Every pointed quotient has dimension at most two in colour $i$, so
all $n$ pieces must have dimension two there.

At a fixed coarse position each such piece is uniquely specified by
the set $I$ of its doubled colours. In cyclic type the nonconstant
powers of $x_1$ and $x_2$ over the singular point occupy the intervals
$[1,p]$ and $[r-b,r-1]$, respectively, since
$x_1x_2=x_1^r=x_2^r=0$. A proportionality between two nonzero powers
must relate the two terminal elements, as one sees by multiplying by
$x_1$ and $x_2$. In that case the intervals meet only at that colour,
which has dimension one. Thus if a colour is doubled, the two lists
of powers are independent, their intersection $I$ is a nonempty
interval, and $p=\max I,\ b=r-\min I$ determine the quotient. At a
smooth coarse position the pointed quotient is regular.

For Klein type the two generators for colour $k$ are $x_k$ and
$x_ix_j$. If $k$ is doubled they are independent, so the two other
colours occur as well. The squares and triple product act by scalars.
The equality $x_k^2(x_ix_j)=(x_ix_jx_k)x_k$ forces both scalars
in this equality to vanish. The resulting pointed algebras are as
follows, up to permutation, with $x_4$ fixed at its coarse value.
\[
\begin{array}{c|l}
 I & \text{pointed quotient with generator }1\\ \hline
 \{3\} & \C[x_1,x_2,x_3]/(x_1^2,x_2^2,x_3^2,x_1x_3,x_2x_3)\\
 \{2,3\} & \C[x_1]/(x_1^2-s)\otimes\C[x_2,x_3]/(x_2,x_3)^2\\
 \{1,2,3\} & \C[x_1,x_2,x_3]/(x_1^2,x_2^2,x_3^2,x_1x_2x_3).
\end{array}
\]
Here $s$ is the value of $x_1^2$. For instance, in the first row any
nonzero relation $x_1x_3=cx_2$ would make $x_1x_2=c^{-1}x_1^2x_3$
proportional to $x_3$. Hence $x_1x_3=x_2x_3=0$, and multiplying
these vanishings by $x_1$ and $x_2$, respectively, shows $x_1^2=x_2^2=0$.
In the second row, $x_2x_3=cx_1$ implies $cx_1x_3=0$, so $c=0$.
These quotients occur at exactly the coarse positions of the
corresponding connected subcurves. In both actions each pointed
quotient with a doubled colour has deviation $+\alpha_I$. In particular the total
deviation on the face is effective.

\emph{McKay equivalence on the face.}
Let $\Phi_3:D^b\operatorname{Coh}(Y)\to D^b_G\operatorname{Coh}(\A^3)$
be the transform with kernel the universal cluster. It is an
equivalence by \cite[Thm.~1.2]{BKR}, since $\A^3$ is smooth of
dimension three and $G\subset\mathrm{SL}_3$. Taking the exterior
product of the kernel with the diagonal on the invariant fourth line
gives an equivalence $\Phi$ from $X$ to $\oc$. The cluster kernel
and the diagonal have their natural $T$-linearizations, so this
construction also acts on the spatially equivariant categories.
The projection formula identifies its $j$th space of derived sections
with $\RG(X,R_j\otimes F)$ for $F\in D^b\operatorname{Coh}(X)$.
In particular $\RH_{\oc}(\OO_{\oc},\Phi(F))=\RG(X,F)$ since
$R_0=\OO_X$. By adjunction and Yoneda, $\Phi(\OO_X)=\OO_{\oc}$,
the polynomial ring with invariant generator $1$. Thus the
map below sends a quotient on the saturated pair face to a
pointed quotient on the saturated orbifold face.
\[
  (\OO_X\twoheadrightarrow F)\ \longmapsto\
  \bigl(\OO_{\A^4}\longrightarrow\Phi(F)\bigr).
\]
To see surjectivity first take $F=\OO_D$ for a single connected
subcurve. The globally generated line $R_j|_D$ has $H^1=0$ and
one or two sections according to whether its degree is zero or one.
In degree one the polynomial sections restrict to a basepoint-free
system on the distinguished $\mathbb P^1$ and hence span its two
sections. The image is the unique pointed quotient of the prescribed
deviation. The assertion for arbitrary objects follows by induction
on the filtrations. Extensions of sheaves in degree zero remain in
degree zero, and the generators of the graded pieces are coarse
functions times the original section. Both transforms are linear
over the coarse ring, so those same functions of the original frame
lift the generators through each extension. The inverse transform
gives extensions of pure curve sheaves, which are again pure.
For a parameter scheme $B$, take the two kernels relative to $B$
and apply derived base change. The filtrations are needed only on
geometric fibres. On each fibre the transformed target is a sheaf
in degree zero. For the relatively perfect transformed complex this
is the fibre criterion for a $B$-flat sheaf. Nakayama's lemma on the
cokernel then gives surjectivity of the transformed frame. The two
inverse constructions therefore identify the moduli functors also
over nonreduced bases.

For equality of the virtual indices we also need the obstruction
maps, the Serre form and the orientation. The kernel commutes with
derived base change, so identifies lifts of a pair complex over
square-zero extensions in both directions, including their
identifications on the base. This identifies the obstruction maps.
Put $R=\C[x_1,x_2,x_3,x_4]$. On the tilting generator
$\bigoplus_jR_j^\vee$, relative duality over $R^G$ identifies
the skew group algebra $R\rtimes G$ with its relative bimodule
dual. The transform gives the same bimodule on the quotient stack.
The ratio of the two trace identifications is a unit of the centre
$R^G$. On the free locus the transform is descent and the two
volumes agree, so the unit is one. Scalar multiplication is the same
central action of $R^G$ on both sides. For the two rank-one complexes
the trace composed with scalar multiplication is the identity.
Removing this common scalar summand identifies their trace-free
endomorphism theories with their Serre pairings.

One can also check that this identification respects the closed
Calabi--Yau class. Write $A=R\rtimes G$. Its diagonal Koszul
resolution over the separable algebra $\C G$ has length four,
so its Hochschild homology $HH_i(A)$ vanishes for $i>4$. In
degree four the filtration by powers of the negative cyclic
variable gives $HC^-_4(A)\cong HH_4(A)$: lifting a top cycle
successively encounters obstruction and ambiguity groups only
in degrees above four. In the sector of $g\in G$ the Koszul
differential contracts with $(x_j-gx_j)_{j=1}^4$. For $g\ne1$
one of these entries is a nonzero element of the domain $R$, so
there is no top cycle. The identity sector gives precisely the
invariant top forms, determined by restriction to the free locus.
The kernel induces a dg Morita equivalence, which preserves the
mixed complex \cite[Thm.~5.2(a)]{Keller}; consequently it carries
the unique closed lift of the volume to the corresponding lift.

The trivial colour of
$\Phi(F)$ is $\RG(F)$, so the tautological insertions also agree.
Finally, the product form of the kernel implies that $\Phi$ commutes
with scaling the fourth operator and the framing map to zero.
The two endpoint hyperbolic evaluations correspond under $\Phi$ and
carry the same degree sign $(-1)^n$.

On each side restriction to the face keeps the zero set of a
nonnegative additive function, namely $n-\beta_i$ or $n-\gamma_i$.
Only terms on the face can contribute to a product on the face,
and the functions scale by $k$ under $\psi^k$. Restriction
therefore commutes with $\PL$ in the completed series ring.
\end{proof}

\subsection{An equivariant lift on the isotropic flag}\label{pairs:lift-section}
To move away from the face, we will attach two framing lines to the
same target. The proof compares two limits of the resulting index in
the relative framing character. Localization initially produces a
rational function, and equality of those limits requires regularity.
The following lemma gives a criterion for an oriented virtual sheaf
with a determinant insertion to lift to equivariant coherent
$K$-theory before inverting characters.

For a torus $U$ acting on $M$, let $G_0^U(M)$ denote the Grothendieck
group of $U$-equivariant coherent sheaves. We compare classes after
extension to the character field, adjoining half-characters when
necessary. An orientation fixes a square root of the determinant
pairing of a quadratic complex. Its spin gerbe records the further
obstruction, in $H^2([M/U],\mu_2)$, to lifting the oriented complex
to a spin structure. For an equivariant line $N$ the Kummer boundary
$\partial N$ is the class of its gerbe of square roots.
\begin{lemma}[Cancellation on the isotropic flag]\label{lem:flag-lift}
Let a complex torus $U$ act on a quasi-projective scheme $M$ with a
$U$-linearized ample line and an oriented equivariant Oh--Thomas
obstruction theory of even virtual rank. Suppose that the spin
gerbe of the quadratic complex on $[M/U]$ has class $\partial N$
for a $U$-linearized line $N$.
Then $\sqrt N\star\widehat{\mathcal O}^{\mathrm{vir}}_M$ is the
localization of a class in the ordinary equivariant coherent group
$G_0^U(M)$. On a torus-fixed component the operator $\sqrt N\star$ multiplies
by the rank-one square root of its class in ordinary $K^0[1/2]$ and
the half-power of its character \cite[eq.~(128)]{OT}. Tensoring by $\lam(B)$ for an equivariant
bundle $B$ preserves this conclusion.
\end{lemma}
\begin{proof}
Choose an equivariant self-dual resolution $[P^\vee\to W\to P]$
and the cone $C\subset W$ of its two-term truncation. Isotropy of
this cone is the consequence of the shifted symplectic structure
used in \cite[Prop.~4.3]{OT}. The linearized ample
line allows equivariant resolutions by twisted vector bundles in
the self-dual construction of \cite[Prop.~4.1, eq.~(112)]{OT}.
One may first stabilize the resolution by an acyclic hyperbolic summand.
Let $\rho:\mathcal F\to M$ be the proper isotropic flag bundle of
\cite[eq.~(19)]{OT}, with positive maximal isotropic bundle
$\Lambda\subset\rho^*W$ of rank $m$. Write $\tau$ for the tautological
section over $\rho^*C$. Form the class
\[
   K=(-1)^m c_m(\Lambda^\vee,\tau)[\mathcal O_{\rho^*C}]
                   \quad\text{in }G_0^U(\mathcal F).
\]
The operator in this expression is specialization followed by the
Kiem--Li cosection-localized Gysin map in \cite[eq.~(98)]{OT}.
Both act on unlocalized coherent $K$-groups equivariantly
\cite[\S7, following eq.~(132)]{OT}. The sign in (99) of that paper
is $(-1)^{m+|\Lambda|}$, and $|\Lambda|=0$ on the positive flag
for the chosen orientation on each component.

On $[\mathcal F/U]$ the spin obstruction of the resolution is
$\partial(\rho^*\det P\otimes\det\Lambda^\vee)$. To see this, a spin
structure on the three-term resolution amounts to a Clifford module
for $\rho^*W$ with prescribed norm line $\rho^*\det P$. This is the
$\mathrm{Spin}^{\mathrm c}$ description. The exterior module from
the isotropic bundle has norm $\det\Lambda$, and tensoring the
module by a line multiplies its norm by the square of that line
\cite[Prop.~5.9 and proof of Thm.~5.22]{KuhnSpin}. This is a
Clifford-module identity on the quotient stack. Kuhn's comparison
with the Oh--Thomas class in Theorem~5.22 is nonequivariant;
the equivariant lift here will come from an actual line on the flag.
By the hypothesis and the Kummer exact sequence there is consequently
a $U$-linearized line $D$ on $\mathcal F$ with
\[
       D^2=\rho^*(N\otimes\det P)\otimes\det\Lambda^\vee .
\]
On a connected component of $\mathcal F^U$ each line is an ordinary
line times a character. Formula (128) takes the product of the
rank-one square roots in ordinary $K$-theory and the character
half-powers. The former are unique in rank one after inverting two
by \cite[Lem.~5.1, Rem.~5.2]{OT}. Compute the individual half-powers
after adjoining half-characters of $U$. Their product is already the
character of $D$, by its square and torsion-freeness of the lattice.
Thus the product of the three root operators for
$\rho^*N,\rho^*\det P,\det\Lambda^\vee$ acts by tensoring with
$D$ on the fixed locus, and hence on localized $G_0^U(\mathcal F)$
by concentration. The operators commute with proper pushforward by
the fixed-locus definition and the projection formula.
Now \cite[eqs.~(99), (103), (133), Defs.~5.7--5.8]{OT} give
\[
     \sqrt N\star\widehat{\mathcal O}^{\mathrm{vir}}_M
                      =\rho_*(D\otimes K)
\]
after localization. The right side is a proper pushforward of an
ordinary equivariant coherent class. This gives the asserted lift.
\end{proof}

\subsection{Translation by a tautological line}\label{pairs:translation-section}
Let $f_{n,\beta}(y)=[q^nQ^\beta]\PL Z_{\pt}$ be the stable-pair
primitive with the orientation fixed in the introduction. Give it
value zero off the positive effective support, including $n=0$.
The following identity will determine these coefficients for either
group. Throughout, square brackets around a character denote the
symmetrized factor $[z]=z^{1/2}-z^{-1/2}$.

\begin{lemma}[Translation of the Euler characteristic]\label{lem:short-translation}
Let $L=\OO_X$ or $L=R_i$, put $h=c_1(L)\cdot\beta$, and let
$y_1,y_2$ be independent mass characters. For every $n>0$,
\begin{equation}\label{transport}
 [y_2^{n-h}] f_{n,\beta}(y_1)=[y_1^n]f_{n-h,\beta}(y_2).
\end{equation}
In particular there are mass-independent spatial coefficients
$c_{n,\beta}$ such that
\[
 f_{n,\beta}(y)=[y^n]c_{n,\beta},\qquad
 c_{n,\beta}=c_{n-\beta_i,\beta}\quad(n>\beta_i).
\]
\end{lemma}
\begin{proof}
The source of the shift $h$ is tensoring one of two ordinary pairs
by $L$. Its curve class stays fixed and its Euler characteristic
changes by $c_1(L)$ paired with that class. To compare the twisted
and untwisted contributions, we realize the two ordinary pairs as
the fixed locus of a single auxiliary problem.

\emph{The auxiliary moduli and its support map.}
Let the framing torus $T_f=(\C^*)^2$ act trivially on $X$ and with
characters $\xi_1,\xi_2$ on the two summands of
$E=\xi_1\OO_X\oplus\xi_2 L$. At fixed $(n,\beta)$ write $M_E$ for
the moduli of maps $s:E\to F$ to a properly supported pure curve
sheaf with zero-dimensional cokernel. Include the empty object when
both indices are zero. We use the cover of $T\times T_f$ times the
two mass tori, on which the original characters have square roots.
The diagonal framing subtorus acts trivially on the problem, since
its scalar on $E$ can also act on $F$. Put $l=\xi_2/\xi_1$.
For the universal target let
\[
     V_1=\xi_1^{-1}\RG_X(F),\qquad
     V_2=\xi_2^{-1}\RG_X(L^{-1}\otimes F).
\]
Here and below relative global sections and Hom complexes are
pushed to the parameter space of the objects in question.

Compactify $Y$ in a smooth projective toric threefold $\bar Y$.
Form $W=\mathbb P_{\bar Y}(\OO\oplus K_{\bar Y})$ by adjoining the
section at infinity $D$ to the total space of $K_{\bar Y}$.
The projection formula for the canonical bundle gives
$K_W=\OO_W(-2D)$. Over $Y$ a canonical form has character
$t_1t_2t_3=w^{-1}$, giving the required fourth coordinate of weight
$w$ on its total space. Extend $L$ by closing a toric divisor and
pull it back to $W$. For a fixed Hilbert polynomial on this smooth
polarized projective fourfold, choose Lin's stability polynomial of
degree at least one. His criterion for one-dimensional targets is
purity and generic generation, and nondegenerate semistable pairs are stable
\cite[Lemmas~2.8, 2.10]{LinPairs}. The projective moduli and
universal pair then exist by \cite[Thm.~1.1]{LinPairs}. The support
condition in $X$ cuts out an open, on which the prescribed numerical
class is locally constant. Restricting the GIT polarization gives
a linearized ample line on $M_E$.

For properness over the support coordinates we need $\RG_X(F)$ to
be a vector bundle. Filter the image of $s$ by its two successive
source summands. The quotients are $\OO$ or $L$ restricted to
subschemes of the support. Apply the coarse-ideal filtration in
Lemma~\ref{face} to these quotients, with either twist $\OO$ or
$L^{-1}$. On the whole reduced fibre each resulting line has degree
zero except for at most one component of degree $1$ or $-1$.
Such a line has $H^1=0$. On a chain remove degree-zero leaves using
surjectivity of evaluation at the attaching node. At the triple
point the constants on the other two branches supply the two
matching conditions. On any quotient of the line the same vanishing
follows by the cohomological dimension bound one for the fibre.
The cokernel of $s$ has dimension zero. It follows by base change
that $V_1,V_2$ are bundles and $\rk V_1=n$.

The action of $\OO(S)$ on the rank-$n$ space of sections defines a
support map
\[
                 M_E\longrightarrow\Sym^n S
\]
by its determinant polynomial law, equivalently by its joint
generalized eigenvalues with multiplicities on geometric fibres.
Every coarse support position occurs since the source lines are
globally generated and their image generates $F$ generically.
To see that this map is proper, extend a generic pair over a trait
in Lin's projective moduli, keeping its support cycle in $\Sym^n S$.
The incidence of that cycle has finite support over the trait. Its
inverse image under the projective map $X\to S$ is proper over the
trait, hence closed also in $W$ over the trait. Flatness keeps the
limiting target on this support. The limit therefore belongs to $X$
and retains its numerical class, which can be measured by the
extended tautological lines.

\emph{The quadratic theory of the framed pair.}
A member of $M_E$ gives a complex $I=[E\xrightarrow{s} F]$ in
degrees $0,1$, together with its identification with $E$ along $D$.
Consider the derived stack
\[
  \operatorname{Perf}(W)\times^{\mathbf R}_{\operatorname{Perf}(D)}
             \{E|_D\},
\]
the fibre of restriction at this framed object. The target of the
mapping stacks, the absolute derived stack $\operatorname{Perf}$
of perfect complexes, has a $2$-shifted symplectic form
\cite[Thm.~2.12]{PTVV}. The schemes $W,D,2D$ are projective, so
their stacks of perfect complexes are locally geometric
\cite[Thm.~3.1, Rem.~3.2]{MPR}, locally of finite presentation since
perfect complexes descend through filtered colimits on a finite
affine cover. We may restrict to bounded-amplitude opens around the
given objects. In \cite[Thm.~3.3(1)]{SpaideFramed}, the additional
effective divisor is zero because $2D$ is anticanonical. The
required restriction from $D+0$ to $D$ is the identity. The theorem
therefore supplies a $(2-\dim W)=-2$ shifted symplectic form on
this fibre.

The pair scheme is open in its classical truncation. Indeed,
$\RH_W(E,E(-D))=0$ since $\OO(-D)$ has degree $-1$ on every
projective-line fibre of $W\to\bar Y$. Also
$\Ext^{<3}_W(F,E(-D))=0$ by codimension three on the smooth
fourfold. The pair triangle now gives
$\Ext^{\le1}_W(I,E(-D))=0$. Restricting the Hom complex of
$I$ into $E$ to $D$ thus gives a unique lift $I\to E$ of the
framing, locally in a classical family. The cone is a flat sheaf on
the open where its derived fibres are sheaves. Purity, generic
generation and avoidance of the boundary are open there. This
recovers the original pair from the framed complex.
Generic generation and purity give trivial framed stabilizers.
The only possible negative self-extension maps the zero-dimensional
cokernel of the section to a subsheaf of the frame, so vanishes.
Serre duality now bounds the centred quadratic complex in degrees
$[-1,1]$. It is
\[
                    \RH_W(I,I(-D))[2].
\]
Composition takes two morphisms vanishing on $D$ to a morphism
twisted by $\OO(-2D)=K_W$, where the Serre trace supplies the form.
Oh--Thomas's isotropy result applies to such quasi-projective
$(-2)$-shifted symplectic schemes \cite[Prop.~4.3 and \S4.3]{OT}.

\emph{A global orientation and a Laurent index.}
Let $p:X\to Y$ forget $x_4$. On the relative support of a family of
targets this map is affine and proper, hence finite. Writing $B=p_*F$,
a target is a sheaf on $Y$ with an endomorphism $X_4$ describing
multiplication by $x_4$. Replace $(X_4,s)$ by $(tX_4,ts)$ for
$t\in\A^1$. The map $s$ here is specified by the images of its
generators over $Y$. The underlying flat $B$ remains fixed. On the
smooth $W$ this gives a perfect family $I_t$, and proper pushforward
gives a family of quadratic perfect complexes even where $I_0$
leaves the pair moduli. The spin gerbe of such a complex is defined
without a three-term amplitude assumption \cite[\S4]{KuhnSpin}.
At zero, $F_0$ is supported on the zero section and the frame map
vanishes. The zero-section Koszul resolution gives a hyperbolic
complex with half
\[
       J=\RH_Y(B,B)[2]\oplus (V_1\oplus V_2)[1].
\]
Indeed, the self-Hom of the sheaf has two trace-dual normal degrees,
the two opposite frame-to-sheaf terms are trace dual, and the
frame-to-frame term vanishes by the fibre calculation above.
Hyperbolic evaluation gives an orientation and its spin obstruction
is $\partial(\det J)$. For the equivariant parameter stack, pullback
along product with $\A^1$ induces isomorphisms on $\mu_2$-cohomology
in degrees $0,1,2$. Over $\C$ this follows from finite-coefficient
comparison and contraction of the affine line on a simplicial
atlas. The orientation at zero therefore extends uniquely and gives
the stated spin class at one.

It remains to identify the line in this obstruction. Apply $\Phi_3$
in families to $B$ and let $P_\rho$ be the perfect complex of
sections of its $\rho$-isotypic summand over the parameter space.
Its support on the affine side is finite over the parameter space.
In the diagonal Koszul resolution the term for
$J'\subseteq\{1,2,3\}$ is a geometric character times
\[
     P_\rho^\vee\otimes P_{\rho+\sum_{j\in J'}\rho_j}
                   \quad\text{with sign }(-1)^{|J'|},
\]
where $\rho_j$ is the colour of $x_j$. For cyclic $G$, toggle the
neutral third coordinate. For Klein $G$, take the complementary
subset, which has the same colour sum since all colours have order
two and $\rho_1+\rho_2+\rho_3=0$. In each case the two perfect
bundle factors coincide and the signs are opposite. Thus in
$\det\RH_Y(B,B)$ only a geometric character survives. Its square
root is defined on our character cover. We have proved
$\partial(\det J)=\partial N$ with $N=(\det V_1\det V_2)^{-1}$.
In particular the rank of $J$ is $-(\rk V_1+\rk V_2)$, since
the same cancellation of the alternating Koszul terms gives zero
rank for the threefold self-Hom. The quadratic theory has
even virtual rank, as required by Lemma~\ref{lem:flag-lift}.

Apply that lemma with the equivariant ample line already constructed
on $M_E$, and tensor the lift by
$\prod_j y_j^{\rk V_j/2}\lam(y_j^{-1}V_j)$. The splitting principle
identifies the localized result with the twisted virtual class with
the two insertions $[y_1V_1^\vee][y_2V_2^\vee]$. Its proper support
pushforward can be followed by the finite map
\[
 \Sym^n S\ \longrightarrow\ \prod_{j=1}^{4}\Sym^n\A^1
\]
whose four components take the elementary symmetric functions separately in
$x_1^{m_1},x_2^{m_2},x_3^{m_3},x_4$, where $m_j$ is the order
of the colour of $x_j$. Finiteness follows because each labelled
coordinate is integral over its elementary symmetric functions
and $\OO(S)$ is finite over the four displayed coordinates. Every
weight of the target affine space is a nontrivial spatial character.
Localization on it only inverts spatial Euler factors. Consequently
the index in each degree is Laurent in $l^{1/2}$ over the field of
spatial and mass characters. This regularity is the reason for
constructing the lift before taking the framing limits.

\emph{Localization in the framing torus.}
Since $T_f$ acts trivially on $W$, a framing-fixed target splits into
weight sheaves. Generic generation and purity allow only the two
framing weights. Thus $F=\xi_1 F_1\oplus \xi_2 F_2$, where
$F_2=L\otimes G_2$, and the sections are ordinary pairs with targets
$F_1,G_2$, either possibly empty. This also identifies the fixed
obstruction maps. Over a derived parameter scheme with trivial
framing-torus action, an equivariant perfect complex on $W$ is a
graded perfect complex. Taking the fibre of its restriction to $D$
at the specified graded frame is done weight by weight. Locally at
the given point every further weight vanishes by derived Nakayama.
The derived fixed fibre is therefore the product of the two
rank-one framed fibres.

For a rank-one block $I_b$ the trace splits off $\OO_W$ from
$\mathbf R\mathcal Hom_W(I_b,I_b)$, and the trace-free summand
vanishes off the compact support of the target. The framed scalar
complex has $\RG_W\OO(-D)=0$. On the support the divisor section
trivializes $\OO(-D)$, and the trace of composition into
$\OO(-2D)=K_W$ is the fourfold Serre trace. Thus restriction
identifies the framed deformation theory and its form with those of
the ordinary fixed-determinant pair. Tensor the second block by
$L^{-1}$ to obtain the theory of $G_2$. At the split endpoint of the
contraction the determinant evaluation of $J$ is the product of the
two diagonal evaluations and the off-diagonal evaluation: in
interlaced hyperbolic bases an exchange of two entire trace-dual
pairs is even. This fixes the relative orientation throughout the
contraction, since its ratio with the product orientation, using
positive framing weights on the moving part, is a $\mu_2$-valued sign.

To obtain the product of the fixed virtual structure sheaves, localize
in the spatial torus as well, and let $Z=Z_1\times Z_2$ be a fully
fixed component. Its induced fixed theory is
$E_Z^\bullet=E_1^\bullet\boxplus E_2^\bullet$, the sum of the two
pullbacks. Each fixed theory has even rank, since its total theory
has even rank and the moving weights occur in dual pairs. In product
embeddings and resolutions the cone is the external product of the
two cones. Their tautological sections are isotropic in separate
orthogonal summands. With the product orientation above, the localized
Chow Whitney formula \cite[Lem.~4.8]{KiemPark} applied to these
sections gives $[Z]^{\vir}=[Z_1]^{\vir}\times[Z_2]^{\vir}$.
Oh--Thomas virtual Riemann--Roch \cite[Thm.~6.1]{OT} gives
\[
 \tau_Z\bigl(\widehat{\OO}^{\vir}_Z\bigr)
       =\sqrt{\operatorname{td}(E_Z^\bullet)}\cap[Z]^{\vir}.
\]
The square-root Todd class is multiplicative. The singular
Riemann--Roch map $\tau_Z:G_0(Z)_{\Q}\to A_*(Z)_{\Q}$ is an
isomorphism for quasi-projective $Z$ and respects external products
(use the localized Chern character in \cite[\S6, before Thm.~6.1]{OT} on external
products of resolutions in smooth ambient schemes). Hence
\[
 \widehat{\OO}^{\vir}_Z=
 \widehat{\OO}^{\vir}_{Z_1}\boxtimes\widehat{\OO}^{\vir}_{Z_2}
 \quad\text{in }G_0(Z)_{\Q}.
\]
All weights of the fixed theories are zero. This identity also
applies when one of the $Z_b$ is singular or positive-dimensional;
the moving characters enter through the normal factor below.

For the moving part define perfect complexes on this product by
\[
\begin{aligned}
 A&=\RG_X(L^{-1}\otimes F_1),        &B'&=\RG_X(F_2),\\
 C_{12}&=\RH_Y(p_*F_1,p_*F_2),       &C_{21}&=\RH_Y(p_*F_2,p_*F_1).
\end{aligned}
\]
Both threefold Hom complexes have rank zero by Riemann--Roch, since
the inputs have dimension at most one. Serre duality gives
$C_{21}^\vee=-w^{-1}C_{12}$ in equivariant $K$-theory. Hence
$\det C_{12}=\det C_{21}$, since twisting a rank-zero complex by a
character preserves its determinant. The off-diagonal part of the endpoint $J$ is
$l(C_{12}-B')+l^{-1}(C_{21}-A)$. The same alternating characters
give a half of the moving virtual tangent at the ordinary pair,
with the opposite overall sign. Indeed the pair triangles give the
framing terms, and the relative two-term resolution with
differential $x_4-X_4$ gives the sheaf-to-sheaf terms. Its underlying
terms are unchanged when $X_4$ is scaled. In the moving complex the
positive and negative framing weights remain trace dual throughout
the contraction. At the endpoint, replacing the chosen negative-weight
half $l^{-1}(A-C_{21})$ by its dual converts to the positive-weight
polarization. This dual exchange changes the orientation and its
bracket by the same sign $(-1)^{\rk A}$, since $\rk C_{21}=0$.
The relative orientation computed there therefore gives the following
factor in Oh--Thomas localization \cite[Thm.~7.3]{OT} in the chosen half,

\begin{equation}\label{pairs:cross}
       \frac{[ly_2A^\vee][l^{-1}y_1(B')^\vee]}
            {[l(B'-C_{12})][l^{-1}(A-C_{21})]} .
\end{equation}
The formula applies on fixed components of positive dimension as well.
We can first localize in spatial weights and then take the two limits
of this factor before pushing forward.

Put $n_1=\chi(F_1)$, $n_2=\chi(G_2)$, $h_1=c_1(L)\cdot[F_1]$
and $h_2=c_1(L)\cdot[G_2]$. Riemann--Roch in dimension one gives
$a=\rk A=n_1-h_1$ and $b=\rk B'=n_2+h_2$. At infinity the first
bracket in the numerator of \eqref{pairs:cross} contributes the
leading determinant $\det(y_2 A^\vee)^{1/2}$, and the second
contributes $(-1)^b\det(y_1(B')^\vee)^{-1/2}$, after removing
the powers of $l$. The denominator contributes
$\det(B'-C_{12})^{1/2}$ and $(-1)^a\det(A-C_{21})^{-1/2}$.
The ranks cancel the powers of $l$, and the equality of the
cross-Hom determinants cancels the remaining bundle factors.
Applying the same computation at zero gives
\[
\begin{array}{c|cc}
 & l\longrightarrow\infty & l\longrightarrow0\\ \hline
 \eqref{pairs:cross}&(-1)^{a+b}y_2^{a/2}y_1^{-b/2}
                     &(-1)^{a+b}y_2^{-a/2}y_1^{b/2}.
\end{array}
\]
The leading determinants are units on the fixed base by the splitting
principle. Multiply the total index by the numerical sign
$(-1)^{\rk V_1+\rk V_2}=(-1)^{n_1+n_2+a+b}$. The two diagonal
factors in both limits now carry their ordinary signs $(-1)^{n_1}$
and $(-1)^{n_2}$.

\emph{The primitive identity.}
The Laurent polynomial in each total degree is bounded at both ends
and hence constant. Its two limits give the same product of rank-one
indices, with the mass rescalings displayed above. To write this
as a series identity, for $\varepsilon=\pm1$ define two monomial
substitutions on the completed series ring with the two masses.
With $h_\alpha=c_1(L)\cdot\alpha$, they are
\[
\begin{aligned}
 S^\varepsilon_1(q^kQ^\alpha)
   &=q^kQ^\alpha\, y_2^{\varepsilon(k-h_\alpha)/2},\\
 S^\varepsilon_2(q^kQ^\alpha)
   &=q^{k+h_\alpha}Q^\alpha\,y_1^{-\varepsilon(k+h_\alpha)/2}.
\end{aligned}
\]
Both fix the coefficient characters. The index shift in $S_2$ is
$\chi(F_2)-\chi(G_2)=h_2$. In particular these substitutions are
continuous on the effective pair subring, since $h_\alpha\ge0$.
Writing $Z_{\pt}(y_j)$ for the ordinary pair series with mass $y_j$,
the equality of the limits is
\[
 S_1^+ Z_{\pt}(y_1)\, S_2^+ Z_{\pt}(y_2)
       = S_1^- Z_{\pt}(y_1)\, S_2^- Z_{\pt}(y_2).
\]
Both substitutions commute with the Adams operations by additivity
in $(k,\alpha)$. Applying $\PL$ and comparing $q^nQ^\beta$ gives
\eqref{transport}. For $L=\OO$ this says that
$f_{n,\beta}(y_1)/[y_1^n]=f_{n,\beta}(y_2)/[y_2^n]$. Independence
of the two masses gives $c_{n,\beta}$. For $L=R_i$ one has
$h=\beta_i$. If $n>\beta_i$ both brackets are nonzero and cancellation
gives the translation. At $n=\beta_i$ the identity reads $0=0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{cyclic}]
The same uniqueness argument will be used in Part~II. For an
effective $\beta\ne0$ put $d=\max_j\beta_j$ and choose any $i$
attaining this maximum. Each use of Lemma~\ref{lem:short-translation}
at $n>d$ lowers the index by $d$. If the terminal index lies in
$0<n<d$, the support bound of Lemma~\ref{face} forces its primitive
to be zero. Otherwise the terminal index is $d$. This proves
\begin{equation}\label{pairs:seed-rule}
          c_{n,\beta}=
          \begin{cases}
              c_{d,\beta}, & d\mid n,\\
              0, & d\nmid n
          \end{cases}\qquad (n>0).
\end{equation}
At $n=d$ the saturated face lemma identifies $[y^d]c_{d,\beta}$
with the orbifold primitive in the same degree and class. The point
primitive has curve class zero. Formula~\eqref{cycorb} thus gives
$c_{d,\beta}=K$ precisely for $d=1$ and $\beta$ the indicator of
an interval, with all other initial values zero. There is no nonempty
pair of class zero. Substituting in \eqref{pairs:seed-rule} proves
\eqref{cycpt}, and plethystic exponentiation of \eqref{cycpt} and
\eqref{cycorb} gives \eqref{crc}.
\end{proof}

In the additive limit $t_j=e^{\epsilon\lambda_j}$,
$y=e^{\epsilon m}$, define $\theta=m(\lambda_3^{-1}+\lambda_4^{-1})$.
For the resolution, \cite[Thm.~6.4]{CKM} identifies this limit of
each $K$-theoretic index with the cohomological invariant in the same
orientation. We apply it to $L=\OO_X$ since the torus preserves
the volume form and the fixed loci of the resolved moduli are proper
as verified in the introduction. On the orbifold the same limit follows
directly from \eqref{vertex}, by replacing each moving bracket with
its leading linear Euler weight. Thus the cyclic stable-pair series is
\begin{equation}\label{cyccoh}
  Z_{\pt}^{\coh}(q,Q)=
   \prod_{1\le i\le j<r}\prod_{\ell\ge1}
                     (1-q^\ell Q_{ij})^{-\ell\theta}.
\end{equation}
Indeed $\psi^k(K[y^\ell])\to\ell\theta$ for every $k\ge1$.
Only finitely many terms contribute to each counting degree, so the
limit can be taken term by term in the exponential. The normalized
cohomological orbifold series is the product of \eqref{cyccoh} with
its $Q\mapsto Q^{-1}$ transform. For example, when $r=2$ the
coefficient of $q^nQ^d$ in the ordinary logarithm of the pair
series is $n\theta/d^2$ if $d\mid n$ and is zero otherwise
$(n,d>0)$.

\section{The Klein four group}\label{kle}

For $G=(\Z/2)^2$ the singular locus of $S=\A^4/G$ consists of three
planes meeting along the fourth coordinate line. At a general point
of each plane the stabilizer has order two. Thus Part~\ref{cyc}
already determines the transverse orbifold theory along all three
branches. A different input, Young's coloured plane-partition formula
and Bryan's numerical DT sign \cite[Thms.~1.5, A.3]{YoungBryan},
determines a threefold specialization at their intersection. The
problem is to recover the fourfold series there with its full
dependence on the equivariant weights. We do this by bounding the
poles and the growth of each primitive. On the resolution the result
gives the initial values for the two-framing recurrence, which then
determines the stable-pair series in the interior.

Denote the three nontrivial colours by $\rho_1,\rho_2,\rho_3$, with
$x_i$ of colour $\rho_i$. For $\varnothing\ne I\subseteq\{1,2,3\}$
let $\alpha_I=\sum_{i\in I}[C_i]$ and $Q_I=\prod_{i\in I}Q_i$.
Write $\widehat i=\{1,2,3\}\setminus\{i\}$. The two types of
spatial coefficient in this case are
\[
 B_i=A_{\widehat i}=\frac{[t_i^2w]}{[t_i^2][w]},
 \qquad A_I=-\frac1{[w]}\quad (|I|=1,3).
\]

\begin{theorem}\label{klein}
In the orientations of the introduction,
\begin{align}
 \PL Z_{\pt}&= H(q,y)\sum_{\varnothing\ne I\subseteq\{1,2,3\}}
                                       A_IQ_I,\label{klept}\\
 \PL(Z_{\orb}/Z_0)&=H(q,y)\sum_{\varnothing\ne I\subseteq\{1,2,3\}}
                                 A_I(Q_I+Q_I^{-1}).\label{kleorb}
\end{align}
\end{theorem}

\subsection{Removing the contributions of the three branches}
Put $U_i=x_i^2$ and $b=x_1x_2x_3$. A monomial is $G$-invariant
precisely when its first three exponents have the same parity. Hence
\[
 S=\operatorname{Spec}\C[U_1,U_2,U_3,b,x_4]/(b^2-U_1U_2U_3).
\]
The $i$th branch plane $\Pi_i$ has coordinates $U_i,x_4$ and equations
$b=U_j=U_k=0$, where $\{i,j,k\}=\{1,2,3\}$. Its equivariant
Euler character as a structure sheaf is
$1/((1-t_i^2)(1-w))$. Let $v=(n,n+\gamma_1,n+\gamma_2,n+\gamma_3)$
be a colour vector of invariant rank $n>0$. We will prove that
subtracting the three transverse cyclic primitives leaves only a
possible pole in the common line direction. More precisely, define
\begin{equation}\label{kle:remainder}
 R_{n,\gamma}
 =[q^nQ^\gamma]\PL(Z_{\orb}/Z_0)
  -[y^n]\sum_{\{i:\,\gamma=\pm\alpha_{\widehat i}\}}B_i .
\end{equation}
Write $z_j=t_j^{1/2}$ for $j=1,2,3$. The rational character ring of
the covering volume and mass tori before localization is
$R_{\rm ch}=\Q[z_1^{\pm1},z_2^{\pm1},z_3^{\pm1},y^{\pm1/2}]$,
with $w^{1/2}=(z_1z_2z_3)^{-1}$. In the following comparison
$G_0(Z)$ denotes the rational group $G_0^{\mathbb T}(Z)$ of equivariant
coherent sheaves. The pole bound to be proved is
\begin{equation}\label{kle:pole}
                        (1-w)R_{n,\gamma}\in R_{\rm ch} .
\end{equation}

By Lemma~\ref{block} the orbifold primitive is the Euler character of
a class on $S$. The morphism $S\to\A^4$ given by $(U_1,U_2,U_3,x_4)$
is finite. Pushforward followed by a graded free resolution on
$\A^4$ gives denominator dividing $(1-w)\prod_i(1-t_i^2)$.
The subtractions in \eqref{kle:remainder} also come from $G_0(S)$.
For $\gamma=0$ subtract the proper pushforward of \eqref{pointclass}
from $X$ to $S$. For $\gamma=\pm\alpha_{\widehat i}$ subtract
$[y^n](t_i^2w-1)\OO_{\Pi_i}$. Its Euler character is $[y^n]B_i$.
We show that these subtractions remove each factor $1-t_i^2$.

Fix $i$ and choose an ordering $j,k$ of $\widehat i$. On $U_i\ne0$
write $G=K_i\times H_i$ with $K_i=\ker\rho_j$ and $H_i=\ker\rho_i$.
The first factor acts freely. Taking its quotient gives coordinates
\[
 (U_i,P,A,x_4)=(x_i^2,x_k/x_i,x_j,x_4),
 \qquad (U_i,P,A,x_4)\longmapsto(U_i,-P,-A,x_4)
\]
for the residual involution. The resulting coarse open embeds in
the full cyclic quotient
\[
 S_i=\A^1_{U_i}\times(\A^2_{P,A}/H_i)\times\A^1_{x_4}.
\]
In particular we have the two open immersions
$S\supset\{U_i\ne0\}\cong S_i\cap\{U_i\ne0\}\subset S_i$.
Regular clusters descend on this open through the finite \'etale
$K_i$-cover. Pullback and descent are inverse for the equivariant
ideals, and the pullback of a regular $H_i$-cluster has the regular
$G$-representation. This also identifies the two resolutions and
their point classes over the common open.

The identification for the orbifold primitive requires the disjoint
factorization maps. First observe that invertible multiplication by
$x_i$ forces $v_g=v_{g+\rho_i}$ in additive colour notation. The
possible indices are precisely
\[
           \gamma=h\alpha_{\widehat i},\qquad
           (v^{\rm res}_0,v^{\rm res}_1)=(n,n+h),\quad |h|\le n.
\]
Indeed $P,A$ generate the odd part over the invariant algebra, so its
rank lies between zero and $2n$. At fixed $U_i\ne0$, take blocks with
bases $\{1\},\{1,P\},\{1,P,A\}$, in the last two cases setting all
quadratic odd products to zero. Placing $n$ such blocks at distinct
fourth coordinates realizes every rank between the bounds. Thus the
indices on the open form the intersection of the ambient index
semigroup with a sublattice. If a sum and one summand belong to this
intersection, so does the other summand whenever it is an ambient
index. Lemma~\ref{lem:free-chart} identifies the oriented coherent
systems and their disjoint-support isomorphisms on the common open.
These identifications apply to every surviving indexed partition in
the open-restriction argument of Lemma~\ref{block}, giving equality
of the corresponding primitive classes. For indices absent on the open the
restriction is zero by \cite[Rem.~3.24]{Thimm}.

The cyclic formula \eqref{cycorb} at $r=2$ computes a character on
the full residual affine quotient $S_i$. Its translation
weights are $t_i^2,w$. It gives the branch character $[y^n]B_i$
exactly for $h=\pm1$, the point character for $h=0$, and zero for
all other $h$. Indeed the independent residual half-characters pull
back to $z_i^2,z_k/z_i,z_j$. Adjoining $z_i$ makes $R_{\rm ch}$
free of rank two over the residual Laurent ring, with the same
mass variable. Thus the cyclic formula pulls back along the
corresponding isogeny of tori.

To use this character identity on an open it must first be an equality
of classes at the prime in question. Let $\mathfrak p$ be a height-one
prime of $R_{\rm ch}$ over $1-z_i^4=1-t_i^2$. The concentration
subgroup of the covering torus is cut out by the characters $\chi$
with $1-\chi\in\mathfrak p$. It fixes $U_i$ and contains the subtorus
$z_i=1$ with $z_j,z_k$ varying. Each of $P^2,A^2,PA,x_4$ has a
nontrivial weight on that subtorus, so the reduced fixed locus in
$S_i$ is the $U_i$-axis. Thomason's concentration theorem
\cite[Thm.~2.1]{Thomason} applies to this diagonalizable action on
the affine scheme $S_i$. Pushforward and equivariant homotopy
invariance give isomorphisms
\[
 (R_{\rm ch})_{\mathfrak p}
   \ \cong\ G_0(\A^1_{U_i})_{\mathfrak p}
   \ \xrightarrow{\ \sim\ }\ G_0(S_i)_{\mathfrak p}.
\]
After passing to the fraction field, concentration at the origin
detects classes by their Euler character. The module at $\mathfrak p$
is torsion-free, so the cyclic primitive class equals the stated
subtraction already there. The punctured axis alone has coherent group
$R_{\rm ch}/(1-t_i^2)$ by the exact sequence for its origin. Its
character over the fraction field carries no information at this prime.

Restricting the equality of classes to $U_i\ne0$ and using the
factorization comparison now shows that the difference on $S$ is
represented at $\mathfrak p$ by a class supported on $U_i=0$.
The other branch planes already restrict to zero on this open.
The reduced complement is finite over the remaining two squares
and $x_4$. By coherent localization and finite pushforward its
character is regular at $\mathfrak p$. This works separately for
each prime and each $i$, proving \eqref{kle:pole}.

\subsection{The primitive on the common line}
Lemma~\ref{omass} gives $R_{n,\gamma}=[y^n]r_{n,\gamma}(t)$ with
$r_{n,\gamma}$ independent of the mass. Extracting the coefficient of
$y^{n/2}$ in \eqref{kle:pole} shows $(1-w)r_{n,\gamma}$ is a Laurent
polynomial in the spatial half-characters. We shall show that there
are constants $a,b,c$ depending on the index for which
\begin{equation}\label{kle:shape}
   r_{n,\gamma}=
   \begin{cases}
     c/[w],&\gamma\ne0,\\
     (a+bw)/(1-w),&\gamma=0 .
   \end{cases}
\end{equation}

First vary the weights along any one-parameter subgroup fixing $w$,
keeping the mass and the constant multipliers of the spatial weights
generic. A bracket of a character of slope $s$ has growth exponent
$|s|/2$ at either end of the parameter. For this calculation use the
half of the tangent character in \eqref{vertex} obtained by omitting
a spatial coordinate instead of $x_4$. Both halves have the same
symmetrization. Their difference is a sum of opposite pairs
$\chi-\chi^{-1}$, which change a bracket only by a sign.
In this half the self-Hom character has a factor $1-w^{-1}$ outside
the invariant part. Its two translates have the same slopes and
opposite multiplicities. The invariant framing space and the
insertion cancel in the absolute-slope sum as well. The orbifold
vertex is therefore bounded at both ends. The point kernel
\eqref{points} is bounded, because the three spatial slopes in each
chart sum to zero, and the branch kernels $B_i$ are bounded.
Products, finite sums in fixed degree and Adams operations preserve
these bounds. A Laurent polynomial bounded at both ends of every
cocharacter fixing $w$ has all exponents on the line spanned by
the character $w^{1/2}$. It follows that $(1-w)r_{n,\gamma}$
is Laurent in $w^{1/2}$ alone.

Next vary $t_j$ alone among $t_1,t_2,t_3$, so $w$ has slope $-1$.
We claim that for a nonregular vector $v$ one can choose $j$ for
which the remainder decays at both ends. Let $g_j$ be the nonidentity
element fixing $x_j$ and let $\{k,l\}=\widehat j$. For a solid
partition $\pi$ write $\rho(p)$ for the colour of the box
$p=(p_1,p_2,p_3,p_4)$ and put
\[
 D_j(s)=\sum_{p\in\pi}\rho(p)(g_j)s^{p_j-p_4},\qquad
 b_j(v)=D_j(1)=v_0+v_{\rho_j}-v_{\rho_k}-v_{\rho_l}.
\]
Here $s$ records the slope. After cancellation of the insertion and
the framing, the remaining character for the slope calculation is
$(\lam D'\,V^\vee V)^G$, with $D'$ the three spatial directions as
in \eqref{vertex}. Project onto invariants by averaging the trace
over the four group elements. The factor $(1-\rho_k)(1-\rho_l)$
vanishes except at $g_j$, where its value is four. The result is
$(1-s^{-1})D_j(s)D_j(s^{-1})$. If $d_a$ is the coefficient of
$s^a$ in $D_j(s)D_j(s^{-1})$, then $d_a=d_{-a}$, and the growth
exponent at either end is
\[
 \frac12\sum_a d_a\bigl(|a|-|a-1|\bigr)
    =-\frac12d_0
    =-\frac12\sum_h\bigl([s^h]D_j(s)\bigr)^2 .
\]
Thus every summand is bounded, with strict decay if $b_j(v)\ne0$.
That conclusion also holds for the coefficient of the plethystic
logarithm. Indeed $b_j$ is additive on products and scales under
Adams operations, so a nonzero total $b_j$ requires a strictly
decaying factor.

The three $b_j$ are the nonidentity rows of the character table of
$G$. They all vanish precisely at $v=(n,n,n,n)$, or $\gamma=0$.
For $\gamma=\pm\alpha_{\widehat j}$ choose its complementary $j$.
Then $b_j\ne0$ and the slopes in the subtracted $B_j$ are $1,2,-1$
for $t_j^2w,t_j^2,w$, giving strict decay there too. Thus for
$\gamma\ne0$, $r_{n,\gamma}(w)$ decays at zero and infinity.
The only half-integral exponent strictly between $0$ and $1$ in
its numerator $(1-w)r_{n,\gamma}$ is $1/2$. This proves the first
line of \eqref{kle:shape}.

For $\gamma=0$ the point term is bounded in this variation. The
three spatial slopes on the central chart are $(-1,1,1)$ up to
permutation, and the three outer charts have slopes $(0,0,1)$
or $(2,0,-1)$. These follow from the central coordinates
$x_kx_l/x_j$ and the outer coordinates described before
Lemma~\ref{face}. Substitution in \eqref{points} gives a nonpositive
growth exponent on each chart. In \eqref{spin} the only spatial
half-power is $w^{N^2/2}$ with $N=\sum_gv_g$, since the four
endomorphism colour ranks sum to $N^2$. Its parity is $N$ modulo
two, which is additive in the degree and scales under Adams
operations. The regular degree has $N=4n$ and the point class
\eqref{pointclass} has integral spatial powers. In this degree the
Laurent numerator therefore has integral exponents in $w$.
Boundedness at both ends gives the second line of \eqref{kle:shape}.

\subsection{Evaluation at the threefold specialization}
It remains to determine the constants in \eqref{kle:shape}.
First set $y=w$ in the fourfold vertex with generic spatial weights.
A solid partition extending in the fourth direction contains the box
of character $w$ and trivial colour. Its insertion vanishes. On a
surviving plane partition $\mu_\pi=0$, and the ideal triangle and
threefold Serre duality give virtual tangent
$\mathsf H(V)-wV_0^\vee$ on $[\A^3/G]$. The ratio of brackets in
\eqref{vertex} is thus its symmetrized threefold DT weight, multiplied
by our degree sign $(-1)^n$.

Now take $w^{1/2}\to1$, keeping two spatial parameters generic.
The plane-partition Zariski tangents have no invariant under the
threefold volume torus. Taking $G$-invariants retains this property,
as used in \cite[proof of Thm.~A.3]{YoungBryan}. Thus each threefold
fixed contribution has a limit on this lift. Serre duality pairs
a tangent weight with its inverse obstruction weight, giving the
numerical DT sign. Bryan's sign changes the three nontrivial colour
variables to their negatives. The factor $(-1)^n$ changes $q_0$
to $-q_0$, so $q=q_0q_1q_2q_3$ is unchanged. To see what the limit
measures, write $M(z,q)=\prod_{\ell\ge1}(1-zq^\ell)^{-\ell}$
and $\widetilde M(z,q)=M(z,q)M(z^{-1},q)$. Young's product
\cite[Thm.~1.5]{YoungBryan} for these colours, with Bryan's sign
substitution \cite[Thm.~A.3]{YoungBryan} and our degree sign, gives
\[
 \left.Z_{\orb}\right|_{y=w,\ w^{1/2}\to1}
   = M(1,q)^4
       \frac{\prod_{|I|=2}\widetilde M(Q_I,q)}
            {\prod_{|I|\in\{1,3\}}\widetilde M(Q_I,q)}.
\]
The coefficient of $q^n z$ in the primitive for $M(z,q)$ is $n$.
Consequently the specialized primitive has coefficient $4n$ in
regular degree, $+n$ on the signed doubletons, and $-n$ on the
signed singletons and triple. These specializations commute with
Adams operations on the specified lift. Each of the four point
charts in \eqref{points} contributes $n$ in the limit, and
$[w^n]B_i\to n$. Subtracting these values in \eqref{kle:remainder}
leaves exactly the signed singleton and triple terms.
Since $[w^n]/[w]\to n$, the first line of \eqref{kle:shape} has
$c=-1$ on those terms and $c=0$ in all other nonregular degrees.

In regular degree the vanishing specialization yields $a+b=0$,
so $r_{n,0}$ is a constant. Simultaneous inversion of all spatial
and mass characters fixes \eqref{vertex}, since its insertion and
half have equal rank. It also fixes the point contribution by
\eqref{points}. Since inversion negates $[y^n]$, it must negate
$r_{n,0}$. The constant is zero. This proves \eqref{kleorb} at
generic characters and mass.

\subsection{From the boundary to the stable-pair interior}
To finish the proof of Theorem~\ref{klein}, fix an effective curve
class $\beta\ne0$. Write $f_{n,\beta}(y)=[q^nQ^\beta]\PL Z_{\pt}$.
The two-framing construction of Lemma~\ref{lem:short-translation}
expresses $f_{n,\beta}(y)=[y^n]c_{n,\beta}$ and gives
\[
 c_{n,\beta}=c_{n-d,\beta}\qquad(n>d),\qquad d=\max_i\beta_i .
\]
Indeed we take for the second source a tautological line $R_i$ with
$\beta_i=d$. There are two possible stopping points for this descent.
If $d\nmid n$, the last positive index is strictly less than $d$ and
its coefficient vanishes by the support bound in Lemma~\ref{face}.
If $d\mid n$, the last positive index is $n=d$. At that index the
two-mass identity \eqref{transport} reads $0=0$. This is the second
stopping case in \eqref{pairs:seed-rule}. Its initial value
comes from the oriented McKay comparison of Lemma~\ref{face}.

More explicitly, on $n=\beta_i$ all orbifold classes are effective
and the primitive agrees with the pair primitive. The face can be
taken before or after $\PL$ because $n-\beta_i$ is nonnegative on
the support, additive on products and homogeneous under Adams
operations. The point term has curve class zero. Formula
\eqref{kleorb} therefore gives the complete initial data
\[
 c_{d,\beta}=
 \begin{cases}
 A_I,&d=1,\quad \beta=\alpha_I,\quad i\in I,\\
 0,&\text{otherwise}.
 \end{cases}
\]
This determines the primitive at every interior index by induction.
In particular only the seven indicator classes have nonzero pair
primitives, and in those classes $d=1$ so their values propagate
to every $n\ge1$. Higher curve multiplicities enter the pair
partition function through the plethystic exponential. This proves
\eqref{klept}. Applying $\PE$ to \eqref{kleorb} gives its product with the
inverse-class transform, proving the correspondence \eqref{crc}.

\subsection{Cohomology and coefficient extraction}
For additive weights $\lambda_1+\lambda_2+\lambda_3+\lambda_4=0$
and mass $m$, set
\[
 \theta_I=
 \begin{cases}
   m\big((2\lambda_i)^{-1}+\lambda_4^{-1}\big),
                   & I=\widehat i,\\
   -m/\lambda_4, & |I|=1\ \text{or}\ 3 .
 \end{cases}
\]
With $t_j=e^{\epsilon\lambda_j}$, $y=e^{\epsilon m}$ one has
$\psi^k([y^\ell]A_I)\to\ell\theta_I$ for every $k\ge1$. Indeed
$[e^{\epsilon x}]\sim\epsilon x$, and replacing $\epsilon$ by
$k\epsilon$ leaves this limit unchanged. Each fixed counting degree
receives finitely many terms. The same cohomological limit used in
\eqref{cyccoh} therefore gives
\begin{align*}
 Z_{\pt}^{\coh}(q,Q)
   &=\prod_{\varnothing\ne I\subseteq\{1,2,3\}}\prod_{\ell\ge1}
                      (1-q^\ell Q_I)^{-\ell\theta_I},\\
 Z_{\orb}^{\coh}/Z_0^{\coh}
   &=Z_{\pt}^{\coh}(q,Q)\,Z_{\pt}^{\coh}(q,Q^{-1}).
\end{align*}

The two group formulas also give a recursion for individual coefficients
at the original generic weights. Let $\mathcal I$ be the nonempty
intervals of the cyclic chain or the nonempty subsets of the three
Klein colours, respectively. Use $A_I=K$ of Theorem~\ref{cyclic}
in the first case and $A_I$ of Theorem~\ref{klein} in the second.
Set $N_{n,\gamma}=[q^nQ^\gamma](Z_{\orb}/Z_0)$. The ordinary
logarithmic derivative $q\,\partial_q\log(Z_{\orb}/Z_0)$ multiplied
by $Z_{\orb}/Z_0$ yields
\begin{equation}\label{kle:coefficients}
\begin{aligned}
  nN_{n,\gamma}
   &=\sum_{u=1}^n\sum_{k\mid u}\frac{u}{k}\,[y^u]
       \sum_{I\in\mathcal I}\psi^k(A_I)
       \big(N_{n-u,\gamma-k\alpha_I}+N_{n-u,\gamma+k\alpha_I}\big),\\
  N_{0,\gamma}&=\mathbf1_{\gamma=0}.
\end{aligned}
\end{equation}
Here $u=k\ell$ is the total counting degree of the $k$th Adams
operation on an index-$\ell$ primitive. Every term on the right
has smaller remaining degree, so these initial values determine
all coefficients uniquely. Keeping only the shifts
$\gamma-k\alpha_I$ gives the recurrence for $Z_{\pt}$. For example,
\[
 [q^2Q_1Q_2Q_3] Z_{\pt}
       =-\frac{[y^2]}{[w]}-\frac{[y]^2}{[w]}(B_1+B_2+B_3).
\]
The first term is the triple-class primitive. The second adds the three
ways to split this class into a single curve and its complementary pair.

There are two direct checks in the Klein-four interior. At $n=2$
start with the empty solid partition and successively adjoin a box
whenever all its predecessors are present. For each
$\gamma=\pm\alpha_I$ discard diagrams exceeding the target
$(2,2+\gamma_1,2+\gamma_2,2+\gamma_3)$ in any colour.
The resulting lists have $14$, $12$ and $13$ diagrams per sign and
subset of size one, two and three, respectively. Clearing bracket
denominators in \eqref{vertex} gives, for all fourteen exponents, the
same Laurent numerator as \eqref{kle:coefficients} multiplied by the
point series \eqref{points}.

On the resolution, fixed pairs on the reduced triple curve also
test the contribution of positive-dimensional fixed loci. Purity
identifies the framed sheaf with a fractional ideal on the three
branches. At the central point only the constants have a weight
in common. When no branch has a pole there, a two-plane of constants
in $\C^3$ containing the diagonal varies in a $\mathbb P^1$.
The independent localization sum in this class agrees with the
one-sided recurrence through $n=10$ at two choices of characters.
At $n=10$ it includes $1{,}207$ points and $45$ projective lines.
Writing $c_i=t_jt_k/t_i$ for the central curve weights, the total
index modulo $1000000007$ at
$(c_1^{1/2},c_2^{1/2},c_3^{1/2},y^{1/2})=(2,3,5,7)$ and
$(3,5,7,11)$ is respectively $587040426$ and $796482852$.

\section*{The two closed formulas in CKM's variables}
Lemma~\ref{face} identifies the framed moduli functors and their
oriented obstruction theories on every saturated face
$n=\beta_i=\gamma_i$. On the three punctured Klein branches,
Lemma~\ref{lem:free-chart} identifies the coherent sheaves and
their disjoint-support maps with those of the residual order-two
model. In the interior it is the equality of the two framed-index
limits in Lemma~\ref{lem:short-translation} that determines the
rank-one indices. We now express their values in CKM's conventions.

\begin{corollary}[Abelian stable pairs]\label{cor:ckm-pt}
Let $G=\mu_r$ or $G=(\Z/2)^2$, and let
$P_{n,\beta}(y)=P_{n,\beta}(X,\OO_X,y)$ denote CKM's stable-pair
index with the orientations of Theorems~\ref{cyclic} and~\ref{klein}.
Then CKM Conjecture~1.1, equivalently Conjecture~4.3 of \cite{CKM},
holds for $G$. In CKM's variables the identity is
\begin{equation}\label{eq:ckm-pt-cor}
 \mathcal Z^{\pt}_{X,\OO_X}(y,Q,q)=
 \PE\!\left(-\sum_{\beta>0}
 \frac{P_{1,\beta}(t_4)[y]Q^\beta}
 {[t_4][y^{1/2}q][y^{1/2}q^{-1}]}\right).
\end{equation}
\end{corollary}
\begin{proof}
The variable $q$ records $\chi(F)$ and $Q_i=Q^{[C_i]}$ records the
$i$th McKay curve. The numerical sign $(-1)^{\chi(F)}$ belongs to
our orientation, so these are CKM's counting variables with no
further sign substitution. Denote by $c_\beta$ the coefficient of
$Q^\beta$ in the curve polynomial multiplying $H(q,y)$ in
\eqref{cycpt} or \eqref{klept}. Since $H(q,y)=[y]q+O(q^2)$,
all products of two positive-degree terms and all Adams operations
of order at least two have degree at least two. Hence
\[
 [qQ^\beta]Z_{\pt}=P_{1,\beta}(y)=[y]c_\beta,\qquad
 \left.[qQ^\beta]Z_{\pt}\right|_{y=t_4}=P_{1,\beta}(t_4)=[t_4]c_\beta .
\]
Thus the geometric indices appearing in \eqref{eq:ckm-pt-cor} are
\[
P_{1,\beta}(t_4)=
\begin{cases}
 [t_3t_4]/[t_3],
      &G=\mu_r,\quad \beta=[C_i]+\cdots+[C_j],\ 1\le i\le j<r,\\
 -1,  &G=(\Z/2)^2,\quad \beta=\alpha_I,\ |I|=1\text{ or }3,\\
 [t_i^2t_4]/[t_i^2],
      &G=(\Z/2)^2,\quad \beta=\alpha_{\widehat i},\\
 0,   &\text{otherwise}.
\end{cases}
\]
CKM computed these degree-one invariants up to orientation in
\cite[Lem.~4.6, Props.~4.10, 4.12]{CKM}. Their order of Klein
characters on $x_1,x_2,x_3$ is $10,01,11$. For
$\{i,j,k\}=\{1,2,3\}$, the volume relation gives
$[t_i^2t_4]=-[t_jt_k/t_i]$. Thus the cyclic values choose the plus
sign of their Proposition~4.10, and all seven Klein values choose
the minus sign in the displayed conventions of their Proposition~4.12.

It remains to identify the dependence on $q$ and the generic mass.
Summing two geometric series in the $q$-adic ring gives
\begin{equation}\label{eq:ckm-H}
 H(q,y)=\frac{[y]q}{(1-y^{1/2}q)(1-y^{-1/2}q)}
 =-\frac{[y]}{[y^{1/2}q][y^{1/2}q^{-1}]}.
\end{equation}
The bracket product in the denominator is
$y^{1/2}+y^{-1/2}-q-q^{-1}$, so this expression expanded at $q=0$
lies in the original half-character ring localized in the spatial weights.
Putting $c_\beta=P_{1,\beta}(t_4)/[t_4]$ into
$\PL Z_{\pt}=H(q,y)\sum_\beta c_\beta Q^\beta$ proves
\eqref{eq:ckm-pt-cor} for all degrees and curve multiplicities.
\end{proof}

For $r=1$ the resolution is $\A^4$ and has no proper curves, so
\eqref{eq:ckm-pt-cor} reads $Z_{\pt}=1$. For the nontrivial groups
CKM established the $n=0,1$ assertion \cite[Prop.~4.15]{CKM}.
They verified the irreducible classes for every $n$ and the following
higher classes \cite[Props.~4.16, 4.18]{CKM}. In cyclic orders two
and three they checked $d[C_i]$ modulo $q^6$ for $d=2,3,4$.
In order three they also checked the two-component classes with
multiplicities $(1,1)$ modulo $q^6$, $(1,2)$ and $(1,3)$ and their
reversals modulo $q^5$, and $(2,2)$ modulo $q^4$. In Klein type
they checked $d[C_i]$ modulo $q^6$ for $d=2,3$ and modulo $q^7$
for $d=4$. Their Remark~4.17 specifies the fixed-point signs used
in the vertex checks. Here Lemma~\ref{face} identifies the oriented
initial values and Lemma~\ref{lem:short-translation} propagates
them to all effective classes.

\begin{corollary}[Orbifold point series]\label{cor:ckm-orb}
With the orientations of the introduction, Conjectures~5.13 and~5.14
of \cite{CKM} hold at generic weights and mass. Write
$D_y(q)=[y^{1/2}q][y^{1/2}q^{-1}]$, $\sigma(z)=z+z^{-1}$ and
\[
 \mathcal F(u,v,z,w;y,q)=
 \frac{[uv][vz][zu]}{[u][v][z][w]}\frac{[y]}{D_y(q)}.
\]
For $G=\mu_r$ put $q=q_{(r)}=q_0\cdots q_{r-1}$ and
$Q_{ij}=q_{[i,j]}=q_i\cdots q_j$. Then
\[
 Z_{\orb}=\PE\!\left(\mathcal F_r+
   \frac{[t_1t_2][y]}{[t_3][w]D_y(q)}
       \sum_{1\le i\le j<r}\sigma(Q_{ij})\right),
\]
where $\mathcal F_r$ is the sum of $\mathcal F(u,v,t_3,w;y,q)$ over
$(u,v)=(t_1^{r-k}t_2^{-k},t_2^{k+1}t_1^{-r+k+1})$, $0\le k<r$.

For $G=(\Z/2)^2$ put $(q_0,Q_1,Q_2,Q_3)=(q_{00},q_{10},q_{01},q_{11})$
and $q=q_{(2,2)}=q_{00}q_{10}q_{01}q_{11}$. For each $i$, let
$c_i=t_jt_k/t_i$ with $\{i,j,k\}=\{1,2,3\}$. Then
\[
 Z_{\orb}=\PE\!\left(\mathcal F_{2,2}+
 \frac{[y]}{[w]D_y(q)}\!
 \left(\sum_{i=1}^3\frac{[c_i]}{[t_i^2]}\sigma(Q_{\widehat i})
      +\sum_{|I|=1,3}\sigma(Q_I)\right)\right),
\]
where $\mathcal F_{2,2}$ is the sum of $\mathcal F(u,v,z,w;y,q)$
over the central triple $(c_1,c_2,c_3)$ and the three outer triples
$(c_i^{-1},t_j^2,t_k^2)$.
\end{corollary}
\begin{proof}
Take the plethystic logarithm of the geometric correspondence
\eqref{crc} and insert Corollary~\ref{cor:ckm-pt} and the smooth
point series \eqref{points}. By \eqref{eq:ckm-H},
$H(q,y)=-[y]/D_y(q)$, so each point chart contributes
$\mathcal F(u,v,z,w;y,q)$. The charts in the proof of
Lemma~\ref{face} give the weight triples displayed above.
The pair and its inverse-curve transform replace each $Q_I$ by
$\sigma(Q_I)$. In cyclic type $[t_3w]=-[t_1t_2]$. In Klein type
$[t_i^2w]=-[c_i]$, while the singleton and triple coefficients
are $-1/[w]$ before multiplication by $H$. This gives both displayed
exponents with the signs of \cite[Conjs.~5.13--5.14]{CKM}.
The degree sign $(-1)^n$ is already in the geometric orientation
($n=v_0$ on the orbifold). In particular, the inverse-curve terms
$q^n Q_I^{-1}$ have nonnegative colour exponents for $n\ge1$ in
\eqref{intro:variables}. The formulas therefore expand in CKM's
original unsigned colour variables.
\end{proof}

For $r=1$ the coloured sum is empty and the sole chart gives the
smooth affine fourfold formula of \cite[Thm.~1.1]{KR}, as recorded in
\cite[Prop.~5.15]{CKM}. CKM verified the orbifold formulas through total coloured length
five for $r=2$, and through length four for $r=3$ and the Klein group,
with the fixed-point sign qualification in their Remark~4.17
\cite[Prop.~5.15]{CKM}. Their Theorem~5.17 proves that Conjecture~4.3
together with the corresponding Conjecture~5.13 or~5.14 implies
Conjecture~5.16. Here the geometric computations in
Theorems~\ref{cyclic} and~\ref{klein} first identify the normalized
orbifold and positive pair series and prove \eqref{crc}.
Corollary~\ref{cor:ckm-orb} rewrites that identity using the
independently evaluated smooth point series.

\end{document}